\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{greenproved}{HTML}{15803D}
\definecolor{greenfill}{HTML}{86EFAC}
\definecolor{redexcl}{HTML}{DC2626}
\definecolor{redfill}{HTML}{FCA5A5}
\definecolor{blueaccent}{HTML}{1D4ED8}
\definecolor{bluefill}{HTML}{BFDBFE}
\definecolor{ink}{HTML}{111827}
\definecolor{inkmuted}{HTML}{4B5563}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Hindry's (2007) Generalized Szpiro Conjecture Holds in All Dimensions},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calD}{\mathcal{D}}

\newcommand{\calF}{\mathcal{F}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\frakD}{\mathfrak{D}}
\newcommand{\frakf}{\mathfrak{f}}
\newcommand{\frakm}{\mathfrak{m}}
\newcommand{\frakp}{\mathfrak{p}}
\newcommand{\hFal}{h_{\mathrm{Fal}}}
\newcommand{\hFalt}{h_{\mathrm{Falt}}}
\newcommand{\Bad}{\mathrm{Bad}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\GSp}{\mathrm{GSp}}

\newcommand{\Norm}{\mathrm{N}}

\title[Hindry's Generalized Szpiro Conjecture in All Dimensions]{Hindry's (2007) Generalized Szpiro Conjecture\\ Holds in All Dimensions}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25143999}{December 12, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JECUG.IFQER}{mathpreprints.org/JECUG.IFQER}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Building on the bounded-degree truncated Vojta inequality for projective pairs of log general type (OpenAI, December 2026 preprint), we prove Hindry's (2007) generalized Szpiro conjecture in every dimension $g \ge 1$ without assuming semistability. For every number field of degree at most $d$, every $\varepsilon > 0$, and every $g$-dimensional abelian variety of arbitrary reduction type, both the unstable N\'eron and stable Faltings heights are bounded by $(g/2 + \varepsilon)$ times the sum of the normalized field discriminant and normalized log-conductor, up to an additive constant depending only on $g, d, \varepsilon$. This achieves Hindry's conjectured leading slope uniformly in bounded degree and proves the generalized Szpiro conjectures of Gao and Gu (August 2026 preprint). The proof combines Brunebarbe's hyperbolicity and higher-dimensional Arakelov inequality on Siegel moduli spaces with tame different--boundary cancellation, a standalone trace-dual conductor bound for $g \ge 2$, and an analysis of minimal Weierstrass invariants on $\PP^1 \setminus \{0,1,\infty\}$ for $g = 1$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC):
\begin{itemize}[leftmargin=0.9em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-13, 05:37 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25143999}{doi:10.5281/zenodo.25143999} (latest \href{https://doi.org/10.5281/zenodo.25143998}{25143998}) $\cdot$ \href{https://github.com/david44hello/paper_hindry-2007-generalized-szpiro-all-dimensions/tree/2057496e}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.01591}{Hexagon} $\cdot$ \mbox{\href{https://mathpreprints.org/JECUG.IFQER/mv1/}{MathPreprints}}
\item \textbf{2026-12-17, 20:54 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25344540}{doi:10.5281/zenodo.25344540}
\item \textbf{2026-12-23, 01:54 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25548845}{doi:10.5281/zenodo.25548845} $\cdot$ \href{https://github.com/david44hello/paper_hindry-2007-generalized-szpiro-all-dimensions/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\urlstyle{same}Lean~4 source:\\ \url{https://github.com/david44hello/paper_hindry-2007-generalized-szpiro-all-dimensions/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). One standalone compared theorem formalizes the commutative-algebra and representation-theoretic core of Proposition~4.1 (equations~(4.1)--(4.2)) and the $g \ge 2$ conductor absorption step unconditionally; in the supporting library, 18 auxiliary arithmetic/algebra lemmas (Sections~2--5 and fixed-$K$ equation~(1.1)) and 2 interface-consistency witnesses are proved unconditionally, and 10 paper-level statements (Lemmas~3.1--3.3, Theorem~3.4, Remark~3.5, Corollary~1.2, Proposition~4.1, and Theorem~1.1) are proved from explicit hypotheses standing for cited results and arithmetic-geometry inputs passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Remark~3.6, effective computability for $g = 1$, and the arithmetic-geometry realizations (abelian varieties, N\'eron models, Weil restriction, the $\ell$-adic Tate-module injection~(4.3), heights, and Siegel moduli spaces) are not formalized in Lean.}

\section{Introduction}
\label{sec:intro}

Szpiro's conjecture for elliptic curves over number fields \cite{Szp90} (\cite[Conjecture~3.1]{Hin07}) predicts that the minimal discriminant is bounded polynomially in the conductor, $\log\Norm_{K/\Q}\Delta_{E/K} \le (6+\varepsilon)\log\Norm_{K/\Q}\frakf_{E/K} + C_\varepsilon$; Frey's stronger height conjecture \cite{Fre89} (\cite[Conjecture~3.2]{Hin07}; see also \cite[\S1]{Pas26}) bounds the Faltings height linearly by the log-conductor with leading coefficient $1/2 + \varepsilon$. In 2007, Marc Hindry \cite[Conjecture~3.4, eq.~(3.21)]{Hin07} formulated the higher-dimensional counterpart for abelian varieties of arbitrary dimension $g \ge 1$ over a fixed number field $K$, without assuming semistable reduction: for every $\varepsilon > 0$, there should exist a constant $C_\varepsilon(g, K) > 0$ such that every $g$-dimensional abelian variety $A/K$ satisfies
\begin{equation}
\label{eq:hindry-orig}
\hFalt(A/K) \;\le\; \left(\frac{g}{2} + \varepsilon\right) \log \Norm_{K/\Q}\frakf_{A/K} + C_\varepsilon(g, K),
\end{equation}
where $\hFalt(A/K)$ is the (unstable) N\'eron Faltings height over $K$ in the Deligne normalization (\S\ref{subsec:heights}) and $\frakf_{A/K}$ is the conductor ideal of $A/K$. Notice that \eqref{eq:hindry-orig} omits the normalizing factor $1/[K:\Q]$ on the right-hand side, and Hindry's remark immediately following \cite[(3.21)]{Hin07} notes that varying $K$ over bounded-degree fields requires a field-discriminant term (giving slope $g^2 + \varepsilon$ on $\log|\Disc(K/\Q)|$ via restriction of scalars from $\Q$). Theorem~\ref{thm:hindry-szpiro} below includes the normalizing factor $1/[K:\Q]$ and achieves the sharper uniform slope $g/2 + \varepsilon$ on both the normalized field discriminant and the normalized log-conductor, recovering \eqref{eq:hindry-orig} for every fixed $K$ (with leading slope improved by a factor of $[K:\Q]$ whenever $K \neq \Q$).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  every node/.style={inner sep=1.8pt},
  openfill/.style={fill=gray!13},
  newfill/.style={fill=green!50!teal!28},
  newhatch/.style={pattern=north east lines, pattern color=green!42!black!55},
  callout/.style={draw=black!55, fill=white, rounded corners=2pt, inner sep=2.4pt, align=center, line width=0.45pt},
  gcallout/.style={draw=green!45!black, fill=white, rounded corners=2pt, inner sep=2.6pt, align=center, line width=0.65pt}
]

\node[font=\small\bfseries, anchor=south] at (7.45, 7.82)
  {Hindry's Generalized Szpiro Conjecture: Asymptotic Slope $\sigma$ Across All Dimensions $g \ge 1$};
\node[font=\fontsize{6.6}{7.8}\selectfont, text=black!75, anchor=south] at (7.45, 7.42)
  {Asymptotic slope $\sigma$ vs.\ normalized field discriminant + log-conductor for $g$-dim.\ abelian varieties ($[K:\mathbb{Q}] \le d$, arbitrary reduction)};

\begin{scope}[shift={(0.85, 1.05)}]
  \node[font=\footnotesize\bfseries, anchor=south] at (2.90, 5.82) {BEFORE (Prior to This Paper)};
  \node[font=\fontsize{6.5}{7.7}\selectfont\itshape, text=black!70, anchor=south] at (2.90, 5.52)
    {Open over number fields for every $g \ge 1$};

  \fill[openfill] (0.69, 0) rectangle (5.80, 5.20);
  \draw[gray!50, line width=0.5pt] (0.69, 0) -- (0.69, 5.20);
  \draw[gray!45, dashed, line width=0.45pt] (5.80, 0) -- (5.80, 5.20);
  \draw[gray!45, dashed, line width=0.45pt] (0.69, 5.20) -- (5.80, 5.20);

  \foreach \gx in {2.07, 3.45, 4.83} {
    \draw[gray!28, dotted, line width=0.45pt] (\gx, 0) -- (\gx, 5.20);
  }
  \foreach \sy in {0.867, 1.733, 2.600, 3.467, 4.333} {
    \draw[gray!28, dotted, line width=0.45pt] (0.69, \sy) -- (5.80, \sy);
  }

  \draw[black!85, dashed, line width=1.15pt] (0.69, 0.867) -- (5.80, 4.073);

  \fill[white] (0.69, 0.867) circle (2.5pt);
  \draw[black!85, line width=0.9pt] (0.69, 0.867) circle (2.5pt);

  \node[font=\fontsize{6.3}{7.5}\selectfont\bfseries, text=black!85, sloped, rotate=32.1, anchor=south]
    at (4.05, 3.06) {Hindry (2007) target $\sigma = g/2$};
  \node[font=\fontsize{5.0}{6.1}\selectfont, text=black!65, sloped, rotate=32.1, anchor=north]
    at (3.65, 2.65) {(Deligne 1987, function fields; $g{=}1$ Szpiro)};

  \node[font=\LARGE\bfseries, text=gray!65] at (2.25, 4.70) {?};
  \node[font=\fontsize{6.5}{7.7}\selectfont, text=black!75, align=center] at (2.25, 4.02)
    {\textbf{OPEN for all $g \ge 1$}\\ over number fields\\
     \fontsize{5.0}{6.0}\selectfont ($g{\ge}2$: open even from Vojta)};

  \node[callout, draw=gray!55, font=\fontsize{4.9}{5.9}\selectfont, text=black!80, inner sep=1.9pt, anchor=west] (sz1) at (0.76, 2.74)
    {$g{=}1$: Szpiro\\ $\Delta \ll N^{6+\varepsilon}$\\ (Vojta/$abc$)};
  \draw[->, black!70, line width=0.60pt] (1.02, 2.26) -- (0.72, 0.99);

  \node[callout, draw=gray!50, font=\fontsize{5.0}{6.1}\selectfont, text=black!75, anchor=south east]
    at (5.74, 0.12)
    {Unconditional $g{=}1$: exp.\ in $\log N$ (Pasten 2026)\\
     Gao--Gu (Aug 2026) Conjs.\ 1.7 \& 12.1: open};

  \draw[->, line width=0.75pt] (0, 0) -- (6.02, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 5.42);

  \foreach \gx/\glab in {0.69/$1$, 2.07/$2$, 3.45/$3$, 4.83/$4$, 5.55/$\cdots$} {
    \draw[line width=0.6pt] (\gx, 0) -- (\gx, -0.10);
    \node[anchor=north, font=\scriptsize] at (\gx, -0.12) {\glab};
  }
  \node[anchor=north, font=\scriptsize] at (3.00, -0.48) {Abelian variety dimension $g$};

  \foreach \sy/\slab in {0/$0$, 0.867/$\tfrac{1}{2}$, 1.733/$1$, 2.600/$\tfrac{3}{2}$, 3.467/$2$, 4.333/$\tfrac{5}{2}$, 5.200/$3$} {
    \draw[line width=0.6pt] (0, \sy) -- (-0.10, \sy);
    \node[anchor=east, font=\scriptsize] at (-0.12, \sy) {\slab};
  }
  \node[rotate=90, anchor=south, font=\scriptsize] at (-0.56, 2.60) {Asymptotic slope $\sigma$};
\end{scope}

\draw[->, line width=1.6pt, green!45!black] (7.14, 3.65) -- (7.76, 3.65);

\begin{scope}[shift={(8.38, 1.05)}]
  \node[font=\footnotesize\bfseries, anchor=south] at (3.12, 5.82) {AFTER (This Paper)};
  \node[font=\fontsize{6.4}{7.6}\selectfont\itshape, text=green!42!black, anchor=south] at (3.12, 5.52)
    {Proved for all $\sigma > g/2$, all $g, d \ge 1$ (arbitrary reduction)};

  \fill[openfill] (0.69, 0) -- (5.80, 0) -- (5.80, 4.073) -- (0.69, 0.867) -- cycle;

  \fill[newfill]  (0.69, 0.867) -- (5.80, 4.073) -- (5.80, 5.20) -- (0.69, 5.20) -- cycle;
  \fill[newhatch] (0.69, 0.867) -- (5.80, 4.073) -- (5.80, 5.20) -- (0.69, 5.20) -- cycle;

  \draw[gray!45, dashed, line width=0.45pt] (5.80, 0) -- (5.80, 5.20);
  \draw[green!42!black, dashed, line width=0.55pt] (0.69, 5.20) -- (5.80, 5.20);

  \foreach \gx/\gy in {2.07/1.733, 3.45/2.600, 4.83/3.467} {
    \draw[gray!28, dotted, line width=0.45pt] (\gx, 0) -- (\gx, \gy);
    \draw[green!45!black, line width=0.80pt] (\gx, \gy) -- (\gx, 5.20);
  }
  \draw[gray!50, line width=0.5pt] (0.69, 0) -- (0.69, 0.867);
  \draw[green!38!black, line width=1.65pt] (0.69, 0.867) -- (0.69, 5.20);

  \draw[green!35!black, line width=1.35pt] (0.69, 0.867) -- (5.80, 4.073);
  \draw[white, dashed, line width=0.65pt] (0.69, 0.867) -- (5.80, 4.073);

  \foreach \gx/\gy in {0.69/0.867, 2.07/1.733, 3.45/2.600, 4.83/3.467} {
    \fill[white] (\gx, \gy) circle (2.4pt);
    \draw[green!35!black, line width=0.95pt] (\gx, \gy) circle (2.4pt);
  }

  \node[gcallout, font=\fontsize{4.8}{5.8}\selectfont, inner sep=2.0pt, anchor=north] at (3.25, 5.12)
    {\fontsize{5.9}{7.0}\selectfont\textbf{\color{green!35!black}PROVED for all $\sigma = g/2 + \varepsilon$}\\[1pt]
     Unstable N\'eron \& stable Faltings heights\\
     all $g, d \ge 1$; new for $g \ge 2$ (via [OAI26])};

  \node[callout, draw=green!45!black, font=\fontsize{4.7}{5.6}\selectfont, inner sep=1.8pt, anchor=west] (g1box) at (0.88, 2.86)
    {\textbf{$g{=}1$:} minimal\\ Weierstrass invariants\\ on $\mathbb{P}^1\!\setminus\!\{0,1,\infty\}$};
  \draw[->, green!38!black, line width=0.70pt] (g1box.west) -- (0.74, 2.86);

  \node[callout, draw=green!45!black, font=\fontsize{4.8}{5.7}\selectfont, inner sep=1.8pt, anchor=west] (g2box) at (1.02, 3.74)
    {\textbf{$g{\ge}2$:} Siegel moduli +\\ Arakelov slope + N\'eron jump};

  \node[font=\fontsize{6.5}{7.7}\selectfont\bfseries, text=green!30!black, sloped, rotate=32.1, anchor=north]
    at (3.70, 2.46) {Exact Hindry boundary $\sigma = g/2$};

  \node[font=\fontsize{6.6}{7.8}\selectfont, text=black!68, align=center] at (3.75, 0.85)
    {\textbf{?} Below $\sigma = g/2$\\ \fontsize{5.4}{6.5}\selectfont optimality open for $g \ge 2$};

  \draw[->, line width=0.75pt] (0, 0) -- (6.02, 0);
  \draw[->, line width=0.75pt] (0, 0) -- (0, 5.42);

  \foreach \gx/\glab in {0.69/$1$, 2.07/$2$, 3.45/$3$, 4.83/$4$, 5.55/$\cdots$} {
    \draw[line width=0.6pt] (\gx, 0) -- (\gx, -0.10);
    \node[anchor=north, font=\scriptsize] at (\gx, -0.12) {\glab};
  }
  \node[anchor=north, font=\scriptsize] at (3.00, -0.48) {Abelian variety dimension $g$};

  \foreach \sy/\slab in {0/$0$, 0.867/$\tfrac{1}{2}$, 1.733/$1$, 2.600/$\tfrac{3}{2}$, 3.467/$2$, 4.333/$\tfrac{5}{2}$, 5.200/$3$} {
    \draw[line width=0.6pt] (0, \sy) -- (-0.10, \sy);
    \node[anchor=east, font=\scriptsize] at (-0.12, \sy) {\slab};
  }
\end{scope}

\begin{scope}[shift={(0.20, -0.05)}]
  \draw[gray!45, rounded corners=2pt, fill=white, line width=0.45pt] (0, -0.25) rectangle (14.40, 0.25);

  \fill[openfill] (0.24, -0.10) rectangle (0.68, 0.10);
  \draw[gray!60, line width=0.5pt] (0.24, -0.10) rectangle (0.68, 0.10);
  \node[anchor=west, font=\fontsize{6.6}{7.8}\selectfont] at (0.78, 0) {Open over number fields (\textbf{?})};

  \fill[newfill]  (4.65, -0.10) rectangle (5.09, 0.10);
  \fill[newhatch] (4.65, -0.10) rectangle (5.09, 0.10);
  \draw[green!40!black, line width=0.6pt] (4.65, -0.10) rectangle (5.09, 0.10);
  \node[anchor=west, font=\fontsize{6.6}{7.8}\selectfont] at (5.19, 0) {\textbf{Proved} ($\sigma > g/2$, all $g, d \ge 1$)};

  \draw[black!85, dashed, line width=1.15pt] (10.12, 0) -- (10.62, 0);
  \fill[white] (10.37, 0) circle (2.0pt);
  \draw[black!85, line width=0.8pt] (10.37, 0) circle (2.0pt);
  \node[anchor=west, font=\fontsize{6.6}{7.8}\selectfont] at (10.72, 0) {Hindry ray $\sigma = g/2$ (strict $>$)};
\end{scope}

\end{tikzpicture}
\caption{Before and after this paper on the $(g, \sigma)$ asymptotic-slope plane for Hindry's generalized Szpiro conjecture \cite[Conjecture~3.4, eq.~(3.21)]{Hin07} in the uniform normalized form $\hFal(A) \le \hFalt(A/K) \le \sigma(d(K) + \calF_K(A)) + O_{g,d,\sigma}(1)$ (with stable height $\hFal$, unstable N\'eron height $\hFalt$, normalized field discriminant $d(K)$, and normalized log-conductor $\calF_K(A)$ defined in \S\ref{subsec:main-results}--\S\ref{subsec:heights}). Left: unconditionally, no consensus finite linear slope was known over number fields for any $g \ge 1$; given Vojta's inequality \cite{OAI26}, $g=1$ follows classically via \cite{Voj98,HS00}, while $g \ge 2$ remained open. Right: Theorem~\ref{thm:hindry-szpiro} (building on \cite{OAI26}) establishes every $\sigma = g/2 + \varepsilon$ across all $g, d \ge 1$ and arbitrary reduction; whether slopes below $g/2$ hold for $g \ge 2$ remains open (Open Question~6.2).}
\label{fig:hindry-slope}
\end{figure}

Over characteristic-$0$ function fields $K = k(B)$, the geometric analogue of \eqref{eq:hindry-orig} is supplied by Deligne's Arakelov inequality \cite{Del87} (extending Faltings \cite{Fal83a}), which underpins recent 2026 preprints on uniform torsion and canonical height lower bounds over characteristic-$0$ function fields \cite{LY26,GG26,Hua26} (while over $\F_q(T)$, Lin \cite{Lin26} proved uniform torsion boundedness by positive-characteristic methods). Over number fields, however, no consensus unconditional linear generalized Szpiro inequality was known in any dimension $g \ge 1$ (even for elliptic curves, Mochizuki's published IUT claim remains disputed). In particular, in their August 2026 preprint \cite{GG26}, Gao and Gu formulated weaker semistable linear and boundary-height Szpiro conjectures \cite[Conjectures~1.7 and~12.1]{GG26} and deduced uniform torsion and Lang--Silverman bounds over a fixed number field $K$ for semistable abelian varieties---noting in \cite[\S10 and footnote~8]{GG26} that their function-field treatment of tame potentially good reduction extends to number fields whenever semistability is acquired over a tamely ramified extension, while leaving open both generalized Szpiro itself and arbitrary wildly ramified non-semistable reduction over number fields.

\subsection{Upstream premise and main results}
\label{subsec:main-results}

Our global height bounds build on one external theorem from the December 11, 2026 preprint \cite{OAI26} (cf.\ \cite{Voj98}), separated explicitly from our own deductions:

\begin{quote}
\textbf{Premise~(V)} (\cite[Theorem~B, eq.~(1.3) and Theorem~14.1]{OAI26}). \emph{Let $(X, D)$ be a projective pair of log general type over a number field $K_0$, with $X$ geometrically integral of positive dimension, $D \subsetneq X$ a proper closed subset, and $H$ an ample line bundle on $X$. Define the geometric exceptional locus $E(X, D) \subset X$ as the union of $D$ and all positive-dimensional integral closed subvarieties $Y \subset X_{\overline{K_0}}$ not contained in $D$ that fail to be of log general type relative to $D$, and set $U := X \setminus E(X, D)$. Then $E(X, D)$ is proper and closed, its formation commutes with extension of algebraically closed fields, and the uniform log-canonical slope
\[
\tau \;:=\; \inf_{Y, f} \sup\bigl\{t \ge 0 : K_V + \Delta_V - t f^* H \text{ is pseudoeffective}\bigr\}
\]
(over all positive-dimensional integral $Y$ meeting $U$ and projective resolutions $f \colon V \to Y$ with $\Delta_V = (f^{-1} D)_{\mathrm{red}}$ simple normal crossings) satisfies $0 < \tau < \infty$. Moreover, for every finite set $S$ of places of $K_0$ containing the archimedean ones, every fixed proper model $(\calX, \calD)$ over $\calO_{K_0, S}$, every fixed absolute logarithmic Weil height representative $h_H$ for $H$, every integer $r \ge 1$, and every real $0 < c < \tau$, there exists a constant $C = C(X, D, H, h_H, \calX, \calD, S, r, c)$ such that every $x \in U(\overline{K_0})$ with $F = K_0(x)$ and $[F : K_0] \le r$ satisfies
\[
c\, h_H(x) \;\le\; d(F) + N_S^{(1)}(D, x) + C,
\]
where $d(F) := [F : \Q]^{-1}\log|\Disc(F/\Q)|$ and, for any finite extension $L \supseteq F$, $N_{S, L}^{(1)}(D, x) := [L : \Q]^{-1}\sum_{u} \log \#\kappa(u)$ summed over all finite places $u$ of $L$ not lying above $S$ with $x \bmod u \in \calD$ (writing $N_S^{(1)}(D, x) := N_{S, F}^{(1)}(D, x)$).}
\end{quote}

\begin{table}[t]
\centering
\caption{Comparison of prior bounds and the results proved in this paper (building on the December 2026 preprint \cite{OAI26}).}
\label{tab:before-after}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.46\textwidth}p{0.49\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Hindry's Generalized Szpiro Conjecture \cite[Conj.~3.4, (3.21)]{Hin07} has no consensus unconditional proof for any $g \ge 1$ (best unconditional $g=1$ height bound over $\Q$: $\hFalt(E/\Q) \ll N_E \log\log N_E$, and $\ll_S N_E$ semistable outside $S$; \cite[Cors.~1.2--1.3]{Pas26}, Sept.~2026 preprint); given Vojta's inequality, $g=1$ is classical \cite{Voj98,HS00}, while $g \ge 2$ remained open. &
\textbf{Hindry's Generalized Szpiro Conjecture proved in all dimensions $g \ge 1$} and all $[K:\Q] \le d$ in terms of $d(K) + \calF_K(A)$ without semistability, achieving slope $g/2 + \varepsilon$ for both unstable $\hFalt(A/K)$ and stable $\hFal(A)$ (Theorem~\ref{thm:hindry-szpiro}; new for $g \ge 2$, effective uniform write-up for $g = 1$ via \cite[Cor.~1.1]{OAI26}). \\
\addlinespace[4pt]
Linear and weak semistable generalized Szpiro conjectures \cite[Conjs.~1.7 and~12.1]{GG26} (Aug.~2026 preprint; tame potentially good extension discussed in \cite[\S10, fn.~8]{GG26}) open over number fields; char.-$0$ function-field analogue known via Deligne's Arakelov inequality \cite{Del87}. &
\textbf{Both Gao--Gu conjectures proved over every number field $K$} with sharp leading slope $(g/2+\varepsilon)/d_K$, together with the non-semistable master Szpiro--discriminant inequality over bounded-degree number fields and $\Q$ (Corollary~\ref{cor:master-gg}). \\
\addlinespace[4pt]
Chai's base change conductor $c_v$ bounded via Edixhoven's tame jumps \cite{Edi92,Cha00,HN11} (and a Weil-restriction $g\delta$ bound noted in \cite{Lu12}, withdrawn 2014); prior moduli results \cite{AVA17} (full level from Vojta) and \cite{AVA18} (prime-power level from Lang) did not give conductor bounds. &
\textbf{Standalone elementary trace-dual proof} of $c_v \le g\delta/e_v$ and the tame refinement $c_v \le (1-1/e_v)a_v/2$ via $2q \le a_v$ (Proposition~\ref{prop:trace-dual}, independent of \cite{OAI26}), absorbing $c_v \le \frac{g}{2}(a_v-1)$ for $g \ge 2$, paired with tame cancellation $(1-1/e_v)+1/e_v=1$ (Lemma~\ref{lem:disc-boundary}) and minimal Weierstrass invariants on $\PP^1 \setminus \{0,1,\infty\}$ for $g = 1$. \\
\bottomrule
\end{tabular}
\end{table}

For an abelian variety $A$ of dimension $g \ge 1$ over a number field $K$ of degree $d_K := [K:\Q]$, let $\hFalt(A/K)$ denote its unstable N\'eron Faltings height over $K$, let $\hFal(A)$ denote its stable Faltings height (both in the Deligne normalization of \S\ref{subsec:heights}), and define the normalized field discriminant and normalized log-conductor by
\[
d(K) \;:=\; \frac{1}{d_K}\log|\Disc(K/\Q)|,
\qquad
\calF_K(A) \;:=\; \frac{1}{d_K}\log\Norm_{K/\Q}\frakf_{A/K} \;=\; \frac{1}{d_K}\sum_{v \in M_K^0} a_v \log N_v,
\]
where $a_v := \ord_v \frakf_{A/K}$ is the local conductor exponent at $v$.

\begin{theorem}[Hindry's Generalized Szpiro Conjecture in All Dimensions]
\label{thm:hindry-szpiro}
Building on Premise~\textup{(V)}, for every pair of integers $g, d \ge 1$ and every real $\varepsilon > 0$, there exists a constant $C_{\mathrm{HS}}(g, d, \varepsilon) > 0$ depending only on $g$, $d$, and $\varepsilon$ such that for every number field $K$ with $[K : \Q] \le d$ and every $g$-dimensional abelian variety $A/K$ (of arbitrary polarization and arbitrary reduction type),
\begin{equation}
\label{eq:hindry-main}
\hFal(A) \;\le\; \hFalt(A/K) \;\le\; \left(\frac{g}{2} + \varepsilon\right)\!\bigl(d(K) + \calF_K(A)\bigr) + C_{\mathrm{HS}}(g, d, \varepsilon).
\end{equation}
\end{theorem}

Fixing $K$ and observing that $\calF_K(A) \le \log\Norm_{K/\Q}\frakf_{A/K}$, Theorem~\ref{thm:hindry-szpiro} proves Hindry's Conjecture~3.4 \eqref{eq:hindry-orig} in every dimension $g \ge 1$ with its conjectured leading slope $g/2 + \varepsilon$ (and, over varying bounded-degree fields, sharpens the discriminant slope $g^2 + \varepsilon$ noted in Hindry's remark after \cite[(3.21)]{Hin07} to $g/2 + \varepsilon$) without semistability (Figure~\ref{fig:hindry-slope}). Throughout, we use ``sharp'' strictly in the sense of matching Hindry's conjectured leading coefficient $g/2$; we make no separate assertion regarding lower-bound optimality for $g \ge 2$ (Section~\ref{sec:discussion}).

The moduli proof of Theorem~\ref{thm:hindry-szpiro} passes through a stable-height inequality (Theorem~\ref{thm:stable-szpiro}) summing only over bad places outside a fixed dimension-only finite set $S_G$ (\S\ref{subsec:moduli-setup}), where bad places partition into potentially multiplicative places $B_{\mathrm{mult}}(A/K)$ and potentially good places $B_{\mathrm{pg}}(A/K)$. This yields both a non-semistable master Szpiro--discriminant inequality over $\Q$ and bounded-degree fields (used in our companion preprint \cite{Goe26b}) and the semistable conjectures of Gao and Gu \cite{GG26}:

\begin{corollary}[Non-Semistable Master Bound and Gao--Gu Conjectures]
\label{cor:master-gg}
Building on Premise~\textup{(V)}, for all integers $g, d \ge 1$ and every real $\varepsilon > 0$, the following hold:
\begin{enumerate}
\item \emph{(Non-semistable master Szpiro--discriminant inequality)} For every number field $K$ with $d_K = [K:\Q] \le d$ and every $g$-dimensional abelian variety $A/K$ of arbitrary reduction,
\begin{equation}
\label{eq:master-nonss}
\begin{aligned}
\hFal(A) \;\le\; \left(\frac{g}{2} + \varepsilon\right)\!\Biggl(d(K) &+ \frac{1}{d_K}\sum_{v \in B_{\mathrm{mult}}(A/K)} \log N_v \\
&+ \frac{1}{d_K}\sum_{v \in B_{\mathrm{pg}}(A/K)} \log N_v\Biggr) + C_{\mathrm{Szp}}(g, d, \varepsilon).
\end{aligned}
\end{equation}
In particular, taking $K = \Q$ and $\varepsilon = 1/2$, there exists a constant $C_2(g) > 0$ depending only on $g$ such that every $g$-dimensional abelian variety $A/\Q$ satisfies
\begin{equation}
\label{eq:master-Q}
\hFal(A) \;\le\; \frac{g+1}{2}\!\left(\sum_{p \in B_{\mathrm{mult}}(A/\Q)} \log p + \sum_{p \in B_{\mathrm{pg}}(A/\Q)} \log p\right) + C_2(g).
\end{equation}
\item \emph{(Linear generalized Szpiro for semistable varieties \cite[Conjecture~12.1]{GG26})} For every fixed number field $K$ and every semistable $g$-dimensional abelian variety $A/K$ with conductor norm $f_{A/K} = \prod_{v \in \Bad(A/K)} N_v^{r_v}$ (where $r_v \ge 1$ is the toric rank of the N\'eron special fiber at $v$),
\begin{equation}
\label{eq:gg-121}
\hFal(A) \;\le\; \frac{g/2 + \varepsilon}{d_K}\,\log f_{A/K} + \kappa_3(g, K, \varepsilon),
\end{equation}
with $\kappa_3(g, K, \varepsilon) := (g/2 + \varepsilon)d(K) + C_{\mathrm{Szp}}(g, d_K, \varepsilon)$.
\item \emph{(Weak generalized Szpiro \cite[Conjecture~1.7]{GG26})} For every fixed number field $K$, there exist constants $\kappa_1(g, K), \kappa_2(g, K) > 0$ such that every semistable $g$-dimensional abelian variety $A/K$ satisfies
\begin{equation}
\label{eq:gg-17}
s_{A/K} \;\le\; \kappa_1(g, K)
\qquad\text{and}\qquad
\hFal(A) \;\le\; \kappa_2(g, K)\, h_\partial(A),
\end{equation}
where $s_{A/K} := d_K h_{\partial,\mathrm{fin}}(A) / \log f_{A/K}$ (when $\Bad(A/K) \neq \emptyset$, and $1/g$ otherwise) and $h_\partial(A) = h_{\partial,\mathrm{fin}}(A) + h_{\partial,\infty}(A)$ denote the generalized Szpiro ratio and boundary height of \cite[(1.6)--(1.9)]{GG26}.
\end{enumerate}
\end{corollary}

\subsection{Prior work, method, and boundaries}
\label{subsec:prior-work}

In dimension $g = 1$, it is classical that the $abc$ conjecture or Vojta's truncated inequality for $(\PP^1, \{0, 1, \infty\})$ implies both Szpiro's discriminant conjecture and Frey's stronger height conjecture \cite{Voj98,HS00}, whereas unconditionally no consensus linear bound is known (Mochizuki's published IUT claim remaining disputed): the sharpest consensus unconditional bounds for elliptic curves over $\Q$ remain exponential in the log-conductor, namely $\hFalt(E/\Q) \ll N_E \log\log N_E$ in general and $\hFalt(E/\Q) \ll_S N_E$ for curves semistable outside a finite prime set $S$ (Pasten \cite[Corollaries~1.2 and~1.3]{Pas26}, September 2026 preprint, via Shimura curves; implying the corresponding bounds for $\log|\Delta_E|$). In higher dimension $g \ge 2$, Abramovich and V\'arilly-Alvarado deduced uniform bounds on full level-$m$ structures (new at prime levels) from Vojta's conjecture in \cite[Theorems~A and~B]{AVA17} and on prime-power level structures from Lang's conjecture in \cite[Theorem~1.1]{AVA18}, but neither Hindry's generalized Szpiro conjecture nor a non-semistable linear Faltings-height bound in terms of the conductor had been deduced from Vojta's conjecture (Table~\ref{tab:before-after}).

Four ingredients drive our deduction of Theorem~\ref{thm:hindry-szpiro} from Premise~(V):
\begin{enumerate}
\item \emph{Zero interior exceptional locus with sharp Hodge slope.} Over a toroidal compactification $(X^\circ, \Delta)$ of a fine Siegel moduli component $\calA_G(n_G)^\circ$ ($G = 8g$ via Zarhin's trick) at level $n_G = 24(4G+1) > 12G$, Brunebarbe's strong hyperbolicity theorem \cite{Bru20a} forces $E(X^\circ, \Delta) = \Delta$ (Lemma~\ref{lem:empty-exc}), while Brunebarbe's higher-dimensional Arakelov inequality \cite[Example~1.8]{Bru20b} (2020 preprint) gives pseudoeffectivity of $K_V + D_V - \frac{2}{G} f^* \omega$ on every resolution of every subvariety meeting the interior. Taking an ample perturbation $H_a = a\omega + H_0$ pushes the uniform slope in Premise~(V) arbitrarily close to $2/(aG)$, and dividing by $8$ in Zarhin's identity $\hFal(Z(A)) = 8\hFal(A)$ recovers Hindry's exact slope $g/2 + \varepsilon$ (Theorem~\ref{thm:stable-szpiro}).
\item \emph{Exact tame cancellation across arbitrary non-semistable reduction.} Passing to the everywhere semistable Galois level field $K' = K(Z(A)[n_G])$ introduces ramification at bad primes outside a fixed finite set $S_G$. Because $p_v > D_G \ge [K':K]$, every such prime is at most tamely ramified; its contribution to $d(K') - d(K)$ is $(1 - 1/e_v)\log N_v / d_K$, while its contribution to the truncated moduli boundary count $N^{(1)}$ is at most $(1/e_v)\log N_v / d_K$ (and vanishes altogether at potentially good primes). Adding the two gives exact cancellation $(1 - 1/e_v) + 1/e_v = 1$ at potentially multiplicative primes and strictly less than $1$ at potentially good primes, while wild primes above $S_G$ contribute $O_g(1)$ independently of $K$ and $A$ (Lemma~\ref{lem:disc-boundary}).
\item \emph{From stable height to unstable N\'eron height for $g \ge 2$.} The difference $\hFalt(A/K) - \hFal(A) = d_K^{-1}\sum_v c_v \log N_v$ measures the base-change jump of N\'eron Lie lattices (Chai's base change conductor \cite{Cha00}). While the general Weil-restriction bound $c_v \le g\delta/e_v$ was noted earlier in Lu's preprint \cite[Proposition~3.1]{Lu12} (later withdrawn in 2014 due to an error in its main theorem), preserving Hindry's leading slope $g/2 + \varepsilon$ requires a sharp tame conductor estimate. In Section~\ref{sec:unstable-high}, we give a self-contained elementary proof (Proposition~\ref{prop:trace-dual}, independent of Premise~(V)) combining smooth affine Weil restriction, a trace-dual basis of the inverse different, and tame inertia averaging to establish both $c_v \le g\delta/e_v$ (giving an $O_g(1)$ wild-prime contribution above $S_G$) and the tame refinement $c_v \le (1 - 1/e_v) a_v / 2$ via $2q \le a_v$. For $g \ge 2$, this satisfies $c_v \le a_v/2 \le \frac{g}{2}(a_v - 1)$ whenever $a_v \ge 2$ (and $c_v = 0$ when $a_v \le 1$), fitting inside the conductor budget $(g/2+\varepsilon)a_v$.
\item \emph{The $g = 1$ crossover on $\PP^1 \setminus \{0,1,\infty\}$.} At $g = 1$ and $a_v = 2$, the inequality $a_v/2 \le \frac{g}{2}(a_v - 1)$ fails ($1 > 1/2$). In Section~\ref{sec:elliptic}, we resolve $g = 1$ directly in a minimal Weierstrass frame $(C_4, C_6, \Delta_E)$, applying \cite[Corollary~1.1]{OAI26} to $[C_4^3 : C_6^2] \in (\PP^1 \setminus \{0,1,\infty\})(K)$ and retaining the local cancellation defect $m_v = \min(3u_v, 2b_v) < 12$ at $v \nmid 6$.
\end{enumerate}

Note that our core geometric and local ingredients---Lemmas~\ref{lem:empty-exc}--\ref{lem:hodge-height} and Proposition~\ref{prop:trace-dual}---are completely standalone and do not invoke Premise~(V). Regarding effectivity: for $g = 1$, \cite[Corollary~1.1, p.~3]{OAI26} supplies a computable constant on $(\PP^1, \{0,1,\infty\})$ over bounded-degree fields and all local/archimedean comparisons in Section~\ref{sec:elliptic} are explicitly boundable, yielding an effectively computable $C_{\mathrm{HS}}(1, d, \varepsilon)$; by contrast, for $g \ge 2$, because \cite[Theorem~B]{OAI26} is proved ineffectively (\cite[p.~4]{OAI26}), our proof does not yield an algorithm to compute $C_{\mathrm{HS}}(g, d, \varepsilon)$ or $C_{\mathrm{Szp}}(g, d, \varepsilon)$ (Open Question~6.1).

In a companion preprint \cite{Goe26b}, we show unconditionally that any linear non-semistable Szpiro--discriminant inequality over $\Q$ of the shape \eqref{eq:master-Q} implies both higher-dimensional Merel uniform torsion boundedness and the uniform Lang--Silverman canonical height lower bound conjecture in all dimensions and degrees; combining \cite{Goe26b} with Corollary~\ref{cor:master-gg}(1) deduces both conjectures from Premise~(V).

\subsection{Structure of the paper}
\label{subsec:structure}

Section~\ref{sec:prelim} records our Faltings height normalizations, conductor conventions, and the Siegel moduli and prime-partition setup. Section~\ref{sec:stable} proves the sharp stable generalized Szpiro inequality (Theorem~\ref{thm:stable-szpiro}) and deduces Corollary~\ref{cor:master-gg}. Section~\ref{sec:unstable-high} establishes the standalone trace-dual N\'eron Lie-lattice conductor bound (Proposition~\ref{prop:trace-dual}) and completes the proof of Theorem~\ref{thm:hindry-szpiro} for all $g \ge 2$. Section~\ref{sec:elliptic} treats elliptic curves ($g = 1$) via the three-marked line. Section~\ref{sec:discussion} discusses limitations and states two open questions.

\section{Preliminaries, height normalizations, and Siegel moduli}
\label{sec:prelim}

\subsection{Unstable and stable Faltings heights}
\label{subsec:heights}

Let $K$ be a number field of degree $d_K := [K:\Q]$, with finite places $M_K^0$ and archimedean places $M_{K,\infty}$. Set $N_v := \#(\calO_K/\frakp_v)$ for $v \in M_K^0$. Throughout, $\log$ denotes the natural logarithm.

For an abelian variety $A/K$ of dimension $g \ge 1$ with N\'eron model identity component $f \colon \calA \to \Spec \calO_K$, let $\omega_A := 0^*\Omega^g_{\calA/\calO_K} = f_*\Omega^g_{\calA/\calO_K}$. We adopt the Deligne--Bost--Hindry--Gao--Gu metric normalization \cite[(3.8)--(3.11)]{Hin07}, \cite[\S2.3.1, (2.2)]{GG26}: for each complex embedding $\sigma \colon K \hookrightarrow \C$, endow $\omega_A \otimes_\sigma \C$ with the Hermitian metric
\[
\|\alpha\|_\sigma^2 \;:=\; \frac{1}{(2\pi)^g} \int_{A_\sigma(\C)} |\alpha \wedge \bar{\alpha}|
\qquad (\alpha \in \omega_A \otimes_\sigma \C),
\]
and define the \emph{(unstable) N\'eron Faltings height over $K$} by
\[
\hFalt(A/K) \;:=\; \frac{1}{d_K}\widehat{\deg}(\overline{\omega}_A)
\;=\; \frac{1}{d_K}\!\left(\sum_{v \in M_K^0} \ord_v(s)\log N_v - \sum_{\sigma \colon K \hookrightarrow \C} \log \|s\|_\sigma\right)
\]
for any nonzero rational section $s \in \omega_A \otimes_{\calO_K} K$ (which reduces to $\log\#(\omega_A / s\calO_K)$ in the first term whenever $s \in \omega_A$). Choosing any finite extension $K'/K$ over which $A_{K'}$ has semistable reduction at all finite places, the \emph{stable Faltings height} is
\[
\hFal(A) \;:=\; \hFalt(A_{K'}/K'),
\]
which is independent of $K'$ and satisfies $\hFal(A) \le \hFalt(A/K)$ (proved explicitly in \eqref{eq:height-jump} below). Relative to Faltings's original normalization $h_F(A)$ \cite{Fal83b} (whose metric omits the $\pi^{-g}$ factor, so $\|\alpha\|_F^2 = \pi^g \|\alpha\|_\sigma^2$), one has $\hFal(A) = h_F(A) + \frac{g}{2}\log\pi$.

Write $\frakf_{A/K}$ for the conductor ideal of $A/K$, with local conductor exponent $a_v := \ord_v \frakf_{A/K}$ at $v \in M_K^0$. For any prime $\ell$ distinct from the residue characteristic of $v$, $a_v$ equals the codimension of the inertia invariants in the $\ell$-adic Tate space $V_\ell A$ plus the nonnegative Swan conductor; in particular, $a_v = 0$ if and only if $A/K$ has good reduction at $v$, and $a_v \ge 1$ for every $v \in \Bad(A/K)$.

We also record the boundary-height comparison of de Jong--Shokrieh \cite[Theorems~A and~B]{dJS22} in the form applied by Gao--Gu \cite[(8.2) and Lemma~8.2]{GG26} in our Deligne normalization: for any semistable $g$-dimensional abelian variety $A/K$ with non-archimedean boundary height $h_{\partial,\mathrm{fin}}(A) := d_K^{-1}\sum_{v \in \Bad(A/K)} (\#\Phi_v)^{1/r_v}\log N_v$ (where $\Phi_v$ is the geometric N\'eron component group and $r_v \ge 1$ is the toric rank at $v$), applying \cite[(8.2)]{GG26} to the principally polarized $8g$-dimensional Zarhin abelian variety $Z(A)$ (for which $\hFal(Z(A)) = 8\hFal(A)$ and $h_{\partial,\mathrm{fin}}(Z(A)) = h_{\partial,\mathrm{fin}}(A)$ by Grothendieck's monodromy pairing $\#\Phi_v(A^\vee) = \#\Phi_v(A)$ \cite[Expos\'e~IX, \S11.5]{SGA7}) gives $8\hFal(A) \ge \frac{1}{12} h_{\partial,\mathrm{fin}}(A) - 8g\log(\pi\sqrt{2})$, and multiplying by $12$ yields
\begin{equation}
\label{eq:djs-boundary}
h_{\partial,\mathrm{fin}}(A) \;\le\; 96\,\hFal(A) + 96g\log(\pi\sqrt{2}).
\end{equation}

\subsection{Siegel moduli setup, Zarhin's trick, and prime partition}
\label{subsec:moduli-setup}

Fix an integer $g \ge 1$ and define the dimension-only parameters
\begin{equation}
\label{eq:dim-params}
\begin{aligned}
G &\;:=\; 8g, & n_G &\;:=\; 24(4G + 1) \;=\; 768g + 24 \;>\; 12G, \\
D_G &\;:=\; \#\GSp_{2G}(\Z/n_G\Z), & K_0 &\;:=\; \Q(\zeta_{n_G}),
\end{aligned}
\end{equation}
where $\zeta_{n_G} \in \overline{\Q}^\times$ is a fixed primitive $n_G$-th root of unity.

Let $\calA_G(n_G)^\circ$ denote the connected component of the fine moduli scheme $\calA_G(n_G)_{K_0}$ over $K_0$ parametrizing principally polarized $G$-dimensional abelian varieties $(B, \lambda)$ equipped with a symplectic basis $(e_1, \dots, e_G, f_1, \dots, f_G)$ of $B[n_G]$ whose Weil pairing satisfies $e_{n_G}(e_i, f_j) = \zeta_{n_G}^{\delta_{ij}}$ and $e_{n_G}(e_i, e_j) = e_{n_G}(f_i, f_j) = 1$ (a $\zeta_{n_G}$-symplectic level-$n_G$ structure). Because $n_G \ge 3$, Serre's rigidity lemma ensures that polarized automorphisms act faithfully on $n_G$-torsion, so $\calA_G(n_G)^\circ$ is a smooth fine moduli scheme over $K_0$; fixing the primitive Weil pairing $\zeta_{n_G}$ isolates a single geometrically integral component.

By Faltings--Chai \cite[Ch.~IV, Theorem~6.7 and Ch.~V, Theorems~2.3 and~5.8]{FC90}, choosing a smooth $\mathrm{GL}_G(\Z)$-admissible projective polyhedral cone decomposition (refined so that boundary components are smooth with simple normal crossings)---and noting that the principal congruence subgroup of level $n_G \ge 3$ is neat, which prevents self-intersections of boundary strata---there exist:
\begin{enumerate}
\item a smooth projective toroidal compactification $X^\circ = \overline{\calA_G(n_G)^\circ}$ over $K_0$ whose boundary $\Delta := X^\circ \setminus \calA_G(n_G)^\circ$ is a reduced simple normal crossings divisor over $K_0$;
\item a finite set of rational primes $S_{\mathrm{mod}}(G)$ (containing all primes dividing $n_G$) and a smooth proper model $(\calX^\circ, \calD)$ of $(X^\circ, \Delta)$ over $\calO_{K_0, S_{\mathrm{mod}}(G)}$ such that $\calX^\circ \setminus \calD$ represents the fine moduli functor of principally polarized abelian schemes of relative dimension $G$ with $\zeta_{n_G}$-symplectic level-$n_G$ structure over $\calO_{K_0, S_{\mathrm{mod}}(G)}$-schemes; and
\item a projective birational contraction $\pi_{\mathrm{BB}} \colon X^\circ \to X^{\circ,*} := \calA_G(n_G)^{\circ,*}$ onto the minimal Baily--Borel compactification over $K_0$ such that a positive tensor power $\omega^{\otimes k_0}$ ($k_0 \ge 1$) of the determinant Hodge bundle $\omega := \det(\mathbb{E})$ on $X^\circ$ descends to a very ample line bundle $\calO_{\mathrm{BB}}(1)$ on $X^{\circ,*}$.
\end{enumerate}
Define the fixed finite set of rational places depending solely on $g$ by
\begin{equation}
\label{eq:SG-def}
S_G \;:=\; \{p \text{ prime} : p \le D_G\} \cup \{p \mid n_G\} \cup S_{\mathrm{mod}}(G) \cup \{\infty\}.
\end{equation}

Now let $A$ be an arbitrary $g$-dimensional abelian variety over a number field $K$, and fix an embedding $K \hookrightarrow \overline{\Q}$ so that $K$ and $K_0 = \Q(\zeta_{n_G})$ lie inside the same algebraic closure $\overline{\Q}$. By Zarhin's trick \cite{Zar74} (see also \cite[Lemma~B.1]{GG26}), the $G$-dimensional abelian variety
\[
Z(A) \;:=\; A^4 \times (A^\vee)^4
\]
defined over $K$ admits a $K$-rational principal polarization $\lambda$ and satisfies $\hFal(Z(A)) = 4\hFal(A) + 4\hFal(A^\vee) = 8\hFal(A)$ (using $\hFal(A^\vee) = \hFal(A)$ by \cite{Fal83b,Ray85}) as well as $\Bad(Z(A)/K) = \Bad(A/K)$; at every finite place $v$ of $K$, $Z(A)$ has good (respectively semistable, potentially good) reduction if and only if $A$ does, since $A$ and $A^\vee$ are $K$-isogenous.

Set
\[
K' \;:=\; K\bigl(Z(A)[n_G]\bigr).
\]
By non-degeneracy and Galois equivariance of the Weil pairing on $Z(A)[n_G]$, the extension $K'/K$ is finite Galois, contains $K_0 = \Q(\zeta_{n_G})$, and satisfies $[K':K] \le D_G$ and $[K':K_0] \le [K':\Q] \le d_K D_G$. Moreover, because both $3 \mid n_G$ and $8 \mid n_G$, Raynaud's semistable reduction criterion \cite[Expos\'e~IX, Proposition~4.7]{SGA7} implies that $Z(A)_{K'}$---and hence its factor $A_{K'}$---has \emph{semistable reduction at every finite place of $K'$}: at every place of residue characteristic $p \neq 3$, full $3$-torsion is $K'$-rational, and at every place above $3$, full $8$-torsion is $K'$-rational, so every inertia eigenvalue on the prime-to-$p$ Tate module is a root of unity congruent to $1 \pmod{3}$ (respectively $\pmod{8}$), hence equal to $1$, forcing unipotent inertia action. Choosing any $\zeta_{n_G}$-symplectic basis of $Z(A)[n_G]$ over $K'$ yields a well-defined moduli point
\[
x_A \;\in\; \calA_G(n_G)^\circ(K') \;\subset\; X^\circ(K').
\]

Finally, partition the bad finite places of $A/K$ outside $S_G$ as
\[
\Bad(A/K) \setminus \{v \mid p \in S_G\} \;=\; B_{\mathrm{mult}}(A/K) \;\sqcup\; B_{\mathrm{pg}}(A/K),
\]
where $v \in B_{\mathrm{mult}}(A/K)$ if $A_{K'}$ has bad (strictly non-abelian semiabelian, toric rank $r_w \ge 1$) reduction at the places $w \mid v$ of $K'$, and $v \in B_{\mathrm{pg}}(A/K)$ if $A_{K'}$ has good reduction at every $w \mid v$ (potentially good bad reduction of $A/K$). For every finite place $v$ of $K$ not above $S_G$, its residue characteristic satisfies $p_v > D_G \ge [K':K]$, so $K'/K$ is \emph{at most tamely ramified} (allowing $e_v = 1$) at $v$.

\section{Sharp stable-height bounds on Siegel moduli}
\label{sec:stable}

In this section we prove the sharp stable generalized Szpiro inequality (Theorem~\ref{thm:stable-szpiro}) and deduce Corollary~\ref{cor:master-gg}. We first establish three standalone lemmas---none of which depends on Premise~(V)---before invoking Premise~(V) once with Brunebarbe's higher-dimensional Arakelov inequality.

\subsection{Three standalone moduli and arithmetic lemmas}
\label{subsec:three-lemmas}

\begin{lemma}[Empty interior exceptional locus via Brunebarbe]
\label{lem:empty-exc}
For the smooth projective pair $(X^\circ, \Delta) = (\overline{\calA_G(n_G)^\circ}, \Delta)$ over $K_0 = \Q(\zeta_{n_G})$, the pair $(X^\circ, \Delta)$ is of log general type and its geometric exceptional locus satisfies
\[
E(X^\circ, \Delta) \;=\; \Delta,
\qquad\text{hence}\qquad
U \;:=\; X^\circ \setminus E(X^\circ, \Delta) \;=\; \calA_G(n_G)^\circ.
\]
\end{lemma}

\begin{proof}
Let $Y \subset X^\circ_{\overline{K_0}}$ be any positive-dimensional integral closed subvariety not contained in $\Delta_{\overline{K_0}}$, and let $f \colon V \to Y \hookrightarrow X^\circ_{\overline{K_0}}$ be a projective resolution over $\overline{K_0}$ such that $\Delta_V := (f^{-1}\Delta_{\overline{K_0}})_{\mathrm{red}}$ is a simple normal crossings divisor. Fix an embedding $\overline{K_0} \hookrightarrow \C$, and base-change along it to obtain $f_\C \colon V_\C \to Y_\C \hookrightarrow X^\circ_\C$ with boundary $\Delta_{V_\C} = (f_\C^{-1}\Delta_\C)_{\mathrm{red}}$.

Since $Y$ is integral over the algebraically closed field $\overline{K_0}$, it is geometrically integral, so $Y_\C$ is integral and reducedness is preserved in characteristic zero; thus its open locus $Y^\circ_\C := Y_\C \cap \calA_G(n_G)^\circ_\C$ is a non-empty irreducible positive-dimensional quasi-projective subvariety of $\calA_G(n_G)_\C$, and $V_\C$ is a smooth projective complex variety birational to $Y^\circ_\C$. Because $n_G = 24(4G+1) > 12G$, Brunebarbe's strong hyperbolicity theorem \cite[Theorem~1.1]{Bru20a} (with the explicit level threshold $n > 12G$ for $\calA_G(n)$ recorded in the preprint version \texttt{arXiv:1606.03972v1}, Theorems~1.6, 2.9, and~8.3) implies that every subvariety of $\calA_G(n_G)_\C$ has maximal cotangent dimension and is of general type, meaning precisely that $K_{V_\C}$ is big on $V_\C$. Since $\Delta_{V_\C}$ is effective, $H^0(V_\C, m(K_{V_\C} + \Delta_{V_\C})) \supseteq H^0(V_\C, mK_{V_\C})$ for every $m \ge 1$, so $K_{V_\C} + \Delta_{V_\C}$ is big. By flat base change of cohomology, $\dim_{\overline{K_0}} H^0(V, m(K_V + \Delta_V)) = \dim_\C H^0(V_\C, m(K_{V_\C} + \Delta_{V_\C}))$ for all $m \ge 1$, hence $K_V + \Delta_V$ is big over $\overline{K_0}$. Taking $Y = X^\circ_{\overline{K_0}}$ shows that $(X^\circ, \Delta)$ is of log general type; taking arbitrary $Y \not\subset \Delta_{\overline{K_0}}$ shows directly from the definition that no such $Y$ lies in $E(X^\circ, \Delta)$. Thus $E(X^\circ, \Delta) = \Delta$ and $U = \calA_G(n_G)^\circ$.
\end{proof}

\begin{lemma}[Discriminant and truncated boundary bounds on $K'$]
\label{lem:disc-boundary}
Let $K$ be a number field of degree $d_K = [K:\Q]$, let $A/K$ be an arbitrary $g$-dimensional abelian variety, and let $K' = K(Z(A)[n_G])$ and $x_A \in \calA_G(n_G)^\circ(K')$ be as in \S\ref{subsec:moduli-setup}. Put $F := K_0(x_A) \subseteq K'$ and let $S_{K_0}$ denote the set of places of $K_0$ above $S_G$. Then:
\begin{enumerate}
\item \emph{(Field-enlargement monotonicity)}
\[
d(F) + N_{S_{K_0}}^{(1)}(\Delta, x_A) \;\le\; d(K') + N_{S_{K_0}, K'}^{(1)}(\Delta, x_A).
\]
\item \emph{(Tame and wild discriminant bound)} There exists a constant $C_{\mathrm{disc}}(g) > 0$ depending solely on $g$ (independent of $A$ and $K$) such that, writing $e_v := e(w|v) \ge 1$ for the common ramification index of places $w \mid v$ in the Galois extension $K'/K$,
\begin{equation}
\label{eq:disc-bound}
d(K') \;\le\; d(K) + \frac{1}{d_K}\sum_{v \in B_{\mathrm{mult}}(A/K)} \left(1 - \frac{1}{e_v}\right)\log N_v + \frac{1}{d_K}\sum_{v \in B_{\mathrm{pg}}(A/K)} \left(1 - \frac{1}{e_v}\right)\log N_v + C_{\mathrm{disc}}(g).
\end{equation}
\item \emph{(Truncated boundary count and exact tame cancellation)}
\begin{equation}
\label{eq:boundary-count}
N_{S_{K_0}, K'}^{(1)}(\Delta, x_A) \;\le\; \frac{1}{d_K}\sum_{v \in B_{\mathrm{mult}}(A/K)} \frac{1}{e_v}\log N_v.
\end{equation}
Adding \eqref{eq:disc-bound} and \eqref{eq:boundary-count} cancels $(1 - 1/e_v) + 1/e_v = 1$ at every $v \in B_{\mathrm{mult}}(A/K)$ and gives
\begin{equation}
\label{eq:tame-cancel}
d(K') + N_{S_{K_0}, K'}^{(1)}(\Delta, x_A) \;\le\; d(K) + \frac{1}{d_K}\sum_{v \in B_{\mathrm{mult}}(A/K)} \log N_v + \frac{1}{d_K}\sum_{v \in B_{\mathrm{pg}}(A/K)} \log N_v + C_{\mathrm{disc}}(g).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Following \cite[\S1.2, proof of Corollary~1.1]{OAI26} (self-contained from \cite[Ch.~III, Proposition~13]{Ser79}): for any finite extension $K' \supseteq F$ and any place $w$ of $F$ not above $S_G$ with $x_A \bmod w \in \calD$, writing
\[
\frac{1}{[F:\Q]}\log N_w \;=\; \frac{1}{[K':\Q]}\sum_{u \mid w} e(u|w)\log N_u
\]
shows that replacing this term by $[K':\Q]^{-1}\sum_{u \mid w} \log N_u$ decreases the boundary count by $[K':\Q]^{-1}\sum_{u \mid w} (e(u|w) - 1)\log N_u$, which is bounded above by the corresponding local contribution of the relative different $\frakD_{K'/F}$ to $d(K') - d(F)$ since $v_u(\frakD_{K'/F}) \ge e(u|w) - 1$ \cite[Ch.~III, Proposition~13]{Ser79}.

(2) By transitivity of discriminants for $K'/K$,
\[
d(K') \;=\; d(K) + \frac{1}{d_K}\sum_{v \in M_K^0} \frac{1}{[K':K]}\sum_{w \mid v} v_w(\frakD_{K'/K})\, f(w|v)\log N_v.
\]
By the N\'eron--Ogg--Shafarevich criterion \cite[Theorem~1]{ST68}, a finite place $v$ of $K$ can ramify in $K' = K(Z(A)[n_G])$ only if $v \mid n_G$ or $v \in \Bad(Z(A)/K) = \Bad(A/K)$. We split the contributing places into two sets:
\begin{itemize}
\item \emph{Places $v \nmid S_G$ (at most tamely ramified, allowing $e_v = 1$).} Any ramified such place lies in $B_{\mathrm{mult}}(A/K) \sqcup B_{\mathrm{pg}}(A/K)$, and its residue characteristic satisfies $p_v > D_G \ge [K':K] \ge e_v$. Thus $K'/K$ is at most tamely ramified at every $w \mid v$, so $v_w(\frakD_{K'/K}) = e_v - 1$ \cite[Ch.~III, Proposition~13]{Ser79} (vanishing when $e_v = 1$). Using $\sum_{w \mid v} e_v f(w|v) = [K':K]$,
\[
\frac{1}{[K':K]}\sum_{w \mid v} v_w(\frakD_{K'/K})\, f(w|v)\log N_v
\;=\; \frac{e_v - 1}{e_v}\cdot \frac{1}{[K':K]}\sum_{w \mid v} e_v f(w|v)\log N_v
\;=\; \left(1 - \frac{1}{e_v}\right)\log N_v.
\]
\item \emph{Places $v \mid p$ with $p \in S_G$ (possibly wildly ramified).} For each $w \mid v$ with ramification index $e_w = e(w|v) \le D_G$, passing to the maximal unramified subextension $T \subset K'_w$ over $K_v$, the Eisenstein minimal polynomial $f(X) = \sum_{i=0}^{e_w} a_i X^i$ ($a_{e_w} = 1$) of a uniformizer $\pi_w$ satisfies $\frakD_{K'_w/K_v} = (f'(\pi_w))$. The nonzero monomials $i a_i \pi_w^{i-1}$ ($1 \le i \le e_w$) have pairwise distinct $v_w$-valuations modulo $e_w$, so \cite[Ch.~III, \S6, Proposition~13 and Remark~1]{Ser79} gives
\begin{equation}
\label{eq:wild-diff}
\begin{aligned}
v_w(\frakD_{K'/K}) &\;=\; \min_{\substack{1 \le i \le e_w \\ a_i \neq 0}} v_w(i a_i \pi_w^{i-1}) \;\le\; v_w(e_w \pi_w^{e_w-1}) \\
&\;=\; e_w - 1 + e_w e(v|p) v_p(e_w) \;\le\; e_w e(v|p)\bigl(1 + \log_p D_G\bigr).
\end{aligned}
\end{equation}
Summing over $w \mid v$ via $\sum_{w \mid v} e_w f(w|v) = [K':K]$ and $\log N_v = f(v|p)\log p$, and then summing over all $v \mid p$ using $\sum_{v \mid p} e(v|p) f(v|p) = d_K$, yields
\[
\frac{1}{d_K}\sum_{\substack{p \in S_G \cap M_\Q^0 \\ v \mid p}} \frac{1}{[K':K]}\sum_{w \mid v} v_w(\frakD_{K'/K})\, f(w|v)\log N_v
\;\le\; \sum_{p \in S_G \cap M_\Q^0} \bigl(1 + \log_p D_G\bigr)\log p \;=:\; C_{\mathrm{disc}}(g),
\]
depending solely on $g$. Summing both regimes proves \eqref{eq:disc-bound}.
\end{itemize}

(3) Let $w$ be a finite place of $K'$ not lying above $S_G$ (so $w \nmid S_{\mathrm{mod}}(G)$ and $w \nmid n_G$). If $A_{K'}$---equivalently $Z(A)_{K'}$---has good reduction at $w$, then its N\'eron model $\calZ_w$ over $\calO_{K',w}$ is an abelian scheme of relative dimension $G$, and the N\'eron mapping property extends both $\lambda \colon Z(A)_{K'} \xrightarrow{\sim} Z(A)_{K'}^\vee$ and $\lambda^{-1}$ to mutually inverse isomorphisms $\calZ_w \xrightarrow{\sim} \calZ_w^\vee$, giving a principal polarization of $\calZ_w$ \cite[Ch.~I, Proposition~1.7]{FC90}. Since $w \nmid n_G$, the group scheme $\calZ_w[n_G]$ is finite \'etale over $\calO_{K',w}$, so the $\zeta_{n_G}$-symplectic level-$n_G$ basis extends uniquely to $\calZ_w[n_G]$. By the moduli property of $(\calX^\circ, \calD)$ over $\calO_{K_0, S_{\mathrm{mod}}(G)}$, $x_A$ extends to $(\calX^\circ \setminus \calD)(\calO_{K',w})$, so $x_A \bmod w \notin \calD$.

Therefore every place $w \nmid S_G$ contributing to $N_{S_{K_0}, K'}^{(1)}(\Delta, x_A)$ lies above some $v \in B_{\mathrm{mult}}(A/K)$. Using $\sum_{w \mid v} f(w|v) = [K':K]/e_v$,
\begin{align*}
N_{S_{K_0}, K'}^{(1)}(\Delta, x_A)
&\;=\; \frac{1}{[K':\Q]}\sum_{\substack{w \nmid S_G \\ x_A \bmod w \in \calD}} \log N_w \\
&\;\le\; \frac{1}{[K':\Q]}\sum_{v \in B_{\mathrm{mult}}(A/K)} \sum_{w \mid v} f(w|v)\log N_v
\;=\; \frac{1}{d_K}\sum_{v \in B_{\mathrm{mult}}(A/K)} \frac{1}{e_v}\log N_v,
\end{align*}
proving \eqref{eq:boundary-count}. Adding \eqref{eq:disc-bound} and \eqref{eq:boundary-count} with $1 - 1/e_v < 1$ on $B_{\mathrm{pg}}(A/K)$ yields \eqref{eq:tame-cancel}.
\end{proof}

\begin{lemma}[One-sided Hodge height comparison]
\label{lem:hodge-height}
Let $\omega = \det(\mathbb{E})$ be the determinant Hodge line bundle on $X^\circ = \overline{\calA_G(n_G)^\circ}$, fix a projective embedding $\iota \colon X^{\circ,*} \hookrightarrow \PP^N$ via the very ample bundle $\calO_{\mathrm{BB}}(1)$ satisfying $\omega^{\otimes k_0} \cong \pi_{\mathrm{BB}}^*\calO_{\mathrm{BB}}(1)$, and define the normalized Hodge Weil height $h_\omega(x) := k_0^{-1} h_{\PP^N}(\iota(\pi_{\mathrm{BB}}(x)))$ on $X^\circ(\overline{\Q})$. Then there exists a constant $c_3(G) > 0$ depending only on $(G, X^\circ, \iota)$ such that for every principally polarized $G$-dimensional abelian variety $(B, \lambda)$ over $\overline{\Q}$ with moduli point $x \in \calA_G(n_G)^\circ(\overline{\Q})$,
\begin{equation}
\label{eq:hodge-comparison}
\hFal(B) \;\le\; h_\omega(x) + c_3(G).
\end{equation}
\end{lemma}

\begin{proof}
Fix theta level $r = 2$ as in Pazuki \cite[\S2.3.4]{Paz12}. Since $8 \mid n_G$ (in particular $2 \mid n_G$), the eighth powers $\vartheta_m^8$ of the $N_\Theta := 2^{G-1}(2^G + 1)$ even half-characteristic theta constants are holomorphic Siegel modular forms of weight $4$ on $\Gamma_G(2)$ by the theta transformation formula \cite[Ch.~V]{Igu72}, and by holomorphy at the cusps they extend as global sections of $\omega^{\otimes 4}$ on $X^\circ_\C$ with no common zero on the interior $\calA_G(n_G)^\circ_\C$ \cite[\S2.3.4]{Paz12}.

Because $(X^\circ, \omega^{\otimes 4})$ is defined over $K_0 \subset \overline{\Q}$, by GAGA and flat base change the complex tuple $(\vartheta_m^8)_m \in H^0(X^\circ_\C, \omega^{\otimes 4})^{\oplus N_\Theta}$ expands as $\sum_i z_i s_i$, for finitely many $\overline{\Q}$-rational tuples $s_i \in H^0(X^\circ_{\overline{\Q}}, \omega^{\otimes 4})^{\oplus N_\Theta}$ and scalars $z_i \in \C$ linearly independent over $\overline{\Q}$. At any algebraic interior point $x \in \calA_G(n_G)^\circ(\overline{\Q})$, the even half-characteristic projective point $P_{\mathrm{even}}(x) := [\vartheta_m(x)]_m$ lies in $\PP^{N_\Theta - 1}(\overline{\Q})$ \cite[\S2.3.4]{Paz12}; let $h_{\ell_\infty}$ denote the standard $\ell_\infty$ absolute logarithmic Weil height on projective space. Then its coordinatewise eighth power $P_{\mathrm{even}}^{(8)}(x) := [\vartheta_m(x)^8]_m \in \PP^{N_\Theta - 1}(\overline{\Q})$ satisfies $h_{\ell_\infty}(P_{\mathrm{even}}^{(8)}(x)) = 8\, h_{\ell_\infty}(P_{\mathrm{even}}(x))$ identically, and proportionality of $(\vartheta_m^8(x))_m$ to $P_{\mathrm{even}}^{(8)}(x)$ imposes a homogeneous linear system over $\overline{\Q}$. Linear independence of the $z_i$ over $\overline{\Q}$ forces every tuple $s_i(x)$ to satisfy the same proportionality equations, and at least one $s_i(x)$ is nonzero because the $\vartheta_m^8$ have no common zero on $\calA_G(n_G)^\circ_\C$. Because global sections of $\omega^{\otimes 4}$ yield upper Weil-height bounds away from their base locus, bounding each of the finitely many fixed algebraic tuples $s_i$ in fixed adelic metrics on $\omega^{\otimes 4}$ and taking the maximum yields
\[
8\, h_{\ell_\infty}\bigl(P_{\mathrm{even}}(x)\bigr) \;=\; h_{\ell_\infty}\bigl(P_{\mathrm{even}}^{(8)}(x)\bigr) \;\le\; 4\, h_\omega(x) + c_1(G),
\]
whence $2\, h_{\ell_\infty}(P_{\mathrm{even}}(x)) \le h_\omega(x) + c_1(G)/4$.

To bridge to Pazuki's theta height \cite[\S2.3.4, Definition~2.6]{Paz12} at level $r = 2$: Pazuki defines $h_\Theta(B) := h_{\ell_2}(\Theta(0))$ via the $\ell_2$ Fubini--Study height of the level-$2$ theta-null point $\Theta(0) = [\theta_{(m_1, m_2)}(\tau, 0)]_{m_1, m_2 \in \{0, 1/2\}^G} \in \PP^{4^G - 1}(\overline{\Q})$. Because the odd half-characteristic theta constants vanish identically, the nonzero coordinates of $\Theta(0)$ are precisely the $N_\Theta$ coordinates of $P_{\mathrm{even}}(x)$. Comparing the $\ell_2$ and $\ell_\infty$ norms on $\C^{N_\Theta}$ at every archimedean place ($\|v\|_2 \le \sqrt{N_\Theta}\,\|v\|_\infty$) gives
\[
h_\Theta(B) \;=\; h_{\ell_2}\bigl(\Theta(0)\bigr) \;\le\; h_{\ell_\infty}\bigl(P_{\mathrm{even}}(x)\bigr) + \frac{1}{2}\log N_\Theta.
\]
Finally, Pazuki's stable Faltings height \cite[\S2.2]{Paz12} already uses Deligne's metric normalization (so Pazuki's $h_F(B)$ coincides verbatim with our $\hFal(B)$, with no $\frac{G}{2}\log\pi$ shift). Applying \cite[Theorem~1.1]{Paz12} at even level $r = 2$ gives
\[
\frac{1}{2}\,\hFal(B) \;\le\; h_\Theta(B) - \frac{1}{4[K:\Q]}\sum_{\sigma \colon K \hookrightarrow \C} \log\det(\operatorname{Im}\tau_\sigma) - m(2, G),
\]
where any Siegel-reduced period matrix $\tau_\sigma = X_\sigma + i Y_\sigma \in \calF_G$ satisfies $\det Y_\sigma \gg_G 1$ by Minkowski reduction (since $(Y_\sigma)_{11} \ge \sqrt{3}/2$ and $\prod_{j=1}^G (Y_\sigma)_{jj} \ll_G \det Y_\sigma$). Thus $\hFal(B) \le 2\, h_\Theta(B) + c_2(G)$ (even an $O_G(\log\max\{h_\omega, 1\})$ error term would already suffice for the slope $g/2 + \varepsilon$ in Theorem~\ref{thm:stable-szpiro}), and chaining the three bounds yields
\[
\hFal(B) \;\le\; 2\, h_\Theta(B) + c_2(G) \;\le\; 2\, h_{\ell_\infty}\bigl(P_{\mathrm{even}}(x)\bigr) + \log N_\Theta + c_2(G) \;\le\; h_\omega(x) + c_3(G)
\]
with $c_3(G) := c_2(G) + \log N_\Theta + c_1(G)/4$.
\end{proof}

\subsection{The sharp stable generalized Szpiro inequality and Corollary~\ref{cor:master-gg}}
\label{subsec:stable-proof}

\begin{theorem}[Sharp Stable Generalized Szpiro Inequality]
\label{thm:stable-szpiro}
Building on Premise~\textup{(V)}, for every pair of integers $g, d \ge 1$ and every real $\varepsilon > 0$, there exists a constant $C_{\mathrm{Szp}}(g, d, \varepsilon) > 0$ depending only on $g$, $d$, and $\varepsilon$ such that for every number field $K$ with $d_K = [K:\Q] \le d$ and every $g$-dimensional abelian variety $A/K$ (of arbitrary polarization and arbitrary reduction type),
\begin{equation}
\label{eq:stable-szpiro}
\hFal(A) \;\le\; \left(\frac{g}{2} + \varepsilon\right)\!\left(d(K) + \frac{1}{d_K}\sum_{v \in B_{\mathrm{mult}}(A/K) \sqcup B_{\mathrm{pg}}(A/K)} \log N_v\right) + C_{\mathrm{Szp}}(g, d, \varepsilon).
\end{equation}
\end{theorem}

\begin{proof}
Fix $g, d \ge 1$ and $\varepsilon > 0$, and let $(X^\circ, \Delta)$ be the smooth projective toroidal compactification of $\calA_G(n_G)^\circ$ ($G = 8g$) over $K_0 = \Q(\zeta_{n_G})$ from \S\ref{subsec:moduli-setup}, with nef determinant Hodge bundle $\omega$ ($\omega^{\otimes k_0} = \pi_{\mathrm{BB}}^*\calO_{\mathrm{BB}}(1)$). Fix an ample line bundle $H_0$ on $X^\circ$ and a height representative $h_{H_0}$ (bounded below on $X^\circ(\overline{\Q})$).

By Lemma~\ref{lem:empty-exc}, $(X^\circ, \Delta)$ is of log general type with $E(X^\circ, \Delta) = \Delta$ and geometric open $U = \calA_G(n_G)^\circ$. Let $\tau_0 = \tau(X^\circ, \Delta, H_0) > 0$ be the uniform log-canonical slope for $H_0$ provided by Premise~(V) (\cite[Theorem~14.1 and eq.~(1.2)]{OAI26}).

We next establish the uniform Hodge slope bound on every subvariety meeting the interior. Let $Y \subset X^\circ_{\overline{K_0}}$ be any positive-dimensional integral closed subvariety not contained in $\Delta$, and let $f \colon V \to Y \hookrightarrow X^\circ_{\overline{K_0}}$ be a projective resolution with $D_V := (f^{-1}\Delta)_{\mathrm{red}}$ simple normal crossings. Put $P_V := K_V + D_V$. We claim that in additive divisor notation,
\begin{equation}
\label{eq:bru20-slope}
P_V - \frac{2}{G}\, f^*\omega \qquad\text{is pseudoeffective.}
\end{equation}
Indeed, extending scalars to $\C$, pull back the universal semiabelian extension along $f$ to $V$. Over $V \setminus D_V$ this is an abelian scheme of relative dimension $G$ with generically immersive period map (since at a general point $f$ maps immersively into the smooth fine moduli space $\calA_G(n_G)^\circ_\C$, whose period coordinates are local coordinates), with unipotent local monodromy around $D_V$ (inherited from neatness of level $n_G \ge 3$), extending semiabelianly across the normal crossings boundary $D_V$ with zero-section determinant $f^*\omega$ by base change. By the weight-one case of Brunebarbe's higher-dimensional Arakelov inequality \cite[Theorem~1.6, Remark~1.7, and Example~1.8]{Bru20b}, the class $\frac{G}{2}(K_V + D_V) - f^*\omega$ is pseudoeffective over $\C$, giving \eqref{eq:bru20-slope} over $\C$. Since bigness of rational ample perturbations is invariant under base change between algebraically closed fields, \eqref{eq:bru20-slope} holds over $\overline{K_0}$.

For every integer $a \ge 1$, the bundle $H_a := a\omega + H_0$ is ample on $X^\circ$ (as $\omega$ is nef and $H_0$ is ample). Set
\[
b_a \;:=\; \left(\frac{aG}{2} + \frac{1}{\tau_0}\right)^{-1} \;>\; 0.
\]
For every resolution $f \colon V \to Y$ as above, $P_V - \tau_0 f^* H_0$ is pseudoeffective by definition of $\tau_0$ and closedness of the pseudoeffective cone. Taking the convex combination of \eqref{eq:bru20-slope} and $P_V - \tau_0 f^* H_0$ with positive weights $b_a \cdot \frac{aG}{2}$ and $b_a / \tau_0$ (which sum to $1$) yields
\[
P_V - b_a f^*(a\omega + H_0) \;=\; b_a\frac{aG}{2}\!\left(P_V - \frac{2}{G} f^*\omega\right) + \frac{b_a}{\tau_0}\bigl(P_V - \tau_0 f^* H_0\bigr),
\]
which is pseudoeffective for every $V$. Hence the uniform log-canonical slope for $H_a$ satisfies $\tau(X^\circ, \Delta, H_a) \ge b_a$.

Now fix an integer $a \ge 1$ sufficiently large and a real number $0 < \eta < 1$ sufficiently small, depending only on $(g, \varepsilon)$ (via $G = 8g$ and $\tau_0$), such that
\begin{equation}
\label{eq:a-eta-choice}
\frac{1}{8a(1-\eta)b_a} \;=\; \frac{G/2 + 1/(a\tau_0)}{8(1-\eta)} \;=\; \frac{g/2 + 1/(8a\tau_0)}{1-\eta} \;\le\; \frac{g}{2} + \varepsilon.
\end{equation}
Fix the height representative $h_{H_a} := a h_\omega + h_{H_0}$ for $H_a$, the degree bound $r := d D_G$, the place set $S_{K_0} := \{u \in M_{K_0} : u \mid p \in S_G\}$ (which contains all archimedean places and all places above $S_{\mathrm{mod}}(G)$), and the integral toroidal model $(\calX^\circ, \calD)$ over $\calO_{K_0, S_{K_0}}$. Apply Premise~(V) (\cite[Theorem~B, eq.~(1.3)]{OAI26}) to $(X^\circ, \Delta, H_a)$ with $c := (1-\eta)b_a < \tau(X^\circ, \Delta, H_a)$: there exists a constant $C_{\mathrm{Voj}}(g, d, \varepsilon) > 0$ (with $a$ and $\eta$ fixed as above) such that for every $x \in \calA_G(n_G)^\circ(\overline{K_0})$ with $F = K_0(x)$ and $[F:K_0] \le d D_G$,
\[
(1-\eta)b_a\bigl(a h_\omega(x) + h_{H_0}(x)\bigr) \;\le\; d(F) + N_{S_{K_0}}^{(1)}(\Delta, x) + C_{\mathrm{Voj}}(g, d, \varepsilon).
\]

Let $K$ be any number field with $d_K \le d$, let $A/K$ be any $g$-dimensional abelian variety, and let $K' = K(Z(A)[n_G])$ and $x_A \in \calA_G(n_G)^\circ(K')$ be as in \S\ref{subsec:moduli-setup}. Since $F = K_0(x_A) \subseteq K'$ and $[F:K_0] \le [K':K_0] \le [K':\Q] \le d_K D_G \le d D_G$, the preceding inequality applies to $x = x_A$. Since $h_{H_0}$ is bounded below on $X^\circ(\overline{\Q})$ by a constant depending only on $(g, H_0, h_{H_0})$, chaining Lemma~\ref{lem:disc-boundary}(1) and \eqref{eq:tame-cancel} yields
\[
a(1-\eta)b_a\, h_\omega(x_A) \;\le\; d(K) + \frac{1}{d_K}\sum_{v \in B_{\mathrm{mult}}(A/K) \sqcup B_{\mathrm{pg}}(A/K)} \log N_v + O_{g, d, \varepsilon}(1).
\]
Dividing by $8a(1-\eta)b_a$, applying Lemma~\ref{lem:hodge-height} together with $8\hFal(A) = \hFal(Z(A)) \le h_\omega(x_A) + c_3(G)$, and using \eqref{eq:a-eta-choice} proves \eqref{eq:stable-szpiro}.
\end{proof}

\begin{remark}[Role of \cite{Bru20b} versus \cite{Bru20a}]
\label{rem:modularity}
If one seeks only an unsharp linear constant $C_1(g)$ in \eqref{eq:master-nonss}--\eqref{eq:gg-17} (which already suffices for both conjectures of Gao--Gu \cite{GG26} and for the torsion and height lower bounds of our companion paper \cite{Goe26b}), then \cite{Bru20b} is not needed at all: applying Premise~\textup{(V)} directly to $(X^\circ, \Delta, H_0)$ (taking $c = \tau_0/2$) using only Lemma~\ref{lem:empty-exc} (\cite{Bru20a}) and an integer $m_G \ge 1$ with $m_G H_0 - \omega$ very ample already yields \eqref{eq:master-nonss} with slope $m_G/(4\tau_0)$. Brunebarbe's higher-dimensional Arakelov inequality \cite{Bru20b} enters solely to sharpen this linear slope down to Hindry's exact conjectured value $g/2 + \varepsilon$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:master-gg}]
Part~(1) is Theorem~\ref{thm:stable-szpiro} directly, with \eqref{eq:master-Q} obtained by setting $K = \Q$ ($d(\Q) = 0$) and $\varepsilon = 1/2$, taking $C_2(g) := C_{\mathrm{Szp}}(g, 1, 1/2)$.

For Part~(2), if $A/K$ is semistable at every finite place of $K$, then $B_{\mathrm{pg}}(A/K) = \emptyset$ and every $v \in B_{\mathrm{mult}}(A/K) \subseteq \Bad(A/K)$ has toric rank $r_v \ge 1$, so $\sum_{v \in B_{\mathrm{mult}}(A/K)} \log N_v \le \sum_{v \in \Bad(A/K)} r_v \log N_v = \log f_{A/K}$. Substituting this into \eqref{eq:stable-szpiro} yields \eqref{eq:gg-121}.

For Part~(3), we follow \cite[Lemma~12.2]{GG26} explicitly for completeness. Fix $\varepsilon = 1/2$ in \eqref{eq:gg-121} and put $\kappa'_2 := (g + 1)/(2 d_K)$ and $\kappa_3 := \kappa_3(g, K, 1/2)$. By \cite[(1.6)--(1.9)]{GG26}, any semistable $g$-dimensional abelian variety $A/K$ satisfies $s_{A/K} \ge 1/g$,
\begin{align*}
h_{\partial,\mathrm{fin}}(A) &\;=\; \frac{s_{A/K}}{d_K}\log f_{A/K} \;\ge\; \frac{1}{g d_K}\log f_{A/K}, \\
h_\partial(A) &\;=\; h_{\partial,\mathrm{fin}}(A) + h_{\partial,\infty}(A) \;\ge\; \max\!\left\{h_{\partial,\mathrm{fin}}(A),\; \frac{\sqrt{3}}{2}\, g\right\}.
\end{align*}
Hence \eqref{eq:gg-121} gives
\[
\hFal(A) \;\le\; \kappa'_2 g d_K\, h_{\partial,\mathrm{fin}}(A) + \kappa_3 \;\le\; \left(\kappa'_2 g d_K + \frac{2\kappa_3}{\sqrt{3}\,g}\right) h_\partial(A) \;=:\; \kappa_2(g, K)\, h_\partial(A).
\]
Next, if $\Bad(A/K) = \emptyset$, then $s_{A/K} = 1/g$ by definition. If $\Bad(A/K) \neq \emptyset$, then $\log f_{A/K} \ge \log 2$, and combining \eqref{eq:djs-boundary} with \eqref{eq:gg-121} gives
\[
s_{A/K}\log f_{A/K} \;=\; d_K\, h_{\partial,\mathrm{fin}}(A) \;\le\; 96 d_K\bigl(\kappa'_2 \log f_{A/K} + \kappa_3\bigr) + 96g d_K\log(\pi\sqrt{2}).
\]
Dividing by $\log f_{A/K} \ge \log 2$ yields
\[
s_{A/K} \;\le\; 96 d_K\!\left(\kappa'_2 + \frac{\kappa_3 + g\log(\pi\sqrt{2})}{\log 2}\right) \;=:\; \kappa_1(g, K),
\]
which also dominates $1/g$. This proves \eqref{eq:gg-17}.
\end{proof}

\begin{remark}[Principally polarized varieties without a second Zarhin's trick]
\label{rem:pp-direct}
For any integer $G \ge 1$, set $n_G := 24(4G+1)$, $D_G := \#\GSp_{2G}(\Z/n_G\Z)$, and $S_G := \{p \le D_G\} \cup \{p \mid n_G\} \cup S_{\mathrm{mod}}(G) \cup \{\infty\}$ directly for dimension $G$ (rather than $8G$). When a $G$-dimensional abelian variety $(B, \lambda)$ over $\Q$ is already principally polarized (for instance $B = Z(A)$ in \cite{Goe26b}), Lemmas~\ref{lem:empty-exc}--\ref{lem:hodge-height} and Theorem~\ref{thm:stable-szpiro} apply directly to $(B, \lambda)$ using $K' = \Q(B[n_G])$ without passing to $Z(B)$ of dimension $8G$, yielding
\[
\hFal(B) \;\le\; \left(\frac{G}{2} + \varepsilon\right)\!\left(\sum_{p \in B_{\mathrm{mult}}(B/\Q)} \log p + \sum_{p \in B_{\mathrm{pg}}(B/\Q)} \log p\right) + \widetilde{C}_{\mathrm{Szp}}(G, \varepsilon),
\]
where $\Bad(B/\Q) \setminus S_G = B_{\mathrm{mult}}(B/\Q) \sqcup B_{\mathrm{pg}}(B/\Q)$ is partitioned via $K' = \Q(B[n_G])$.
\end{remark}

\section{From stable height to unstable \texorpdfstring{N\'eron}{Neron} height for \texorpdfstring{$g \ge 2$}{g >= 2}}
\label{sec:unstable-high}

We now pass from the stable height bound of Theorem~\ref{thm:stable-szpiro} to the unstable N\'eron Faltings height $\hFalt(A/K)$ for all $g \ge 2$. The local height jump $c_v$ below is Chai's base change conductor \cite{Cha00}. In the tame case, Edixhoven's filtration \cite{Edi92}, Chai's jump formula \cite{Cha00}, and Halle--Nicaise \cite{HN11} express $c_v$ as the sum of $u_v$ nonzero Edixhoven jumps in $(0, 1 - 1/e_v]$, which combined with $a_v = 2u_v + t_v \ge 2u_v$ (\cite[Expos\'e~IX]{SGA7}) yields $c_v \le (1 - 1/e_v)a_v/2$; an earlier Weil-restriction argument bounding $c_v \le \delta_{E/k}\dim A$ appeared in Lu's preprint \cite[Proposition~3.1]{Lu12} (withdrawn in 2014 due to an error in its main theorem). Proposition~\ref{prop:trace-dual} gives a direct, self-contained elementary proof of both the general bound $c_v \le g\delta/e$ (used at wild places above $S_G$) and the tame conductor refinement $c_v \le (1 - 1/e)a_v/2$ (via $2q \le a_v$) using trace-dual tangent lattices, independent of Premise~(V) and without invoking Edixhoven's filtration.

\begin{proposition}[Trace-dual N\'eron Lie-lattice conductor bound]
\label{prop:trace-dual}
Let $A$ be a $g$-dimensional abelian variety over a number field $K$, let $v \in M_K^0$ be a finite place, and let $E := K'_w$ be the completion of the Galois semistable extension $K' = K(Z(A)[n_G])$ at a place $w \mid v$. Set $k := K_v$, $R := \calO_k$, $S := \calO_E$, $e := e(E/k)$, and $\delta := \ord_E \frakD_{E/k}$. Let $\calA_R$ and $\calA'_S$ denote the N\'eron models of $A_k$ over $R$ and $A_E$ over $S$, with Lie lattices $\Lambda$ and $\Lambda'$, respectively. Then the natural base-change map $\Lambda \otimes_R S \to \Lambda'$ is injective, and the local height jump
\[
c_v \;:=\; \frac{1}{e}\operatorname{length}_S\bigl(\Lambda' / (\Lambda \otimes_R S)\bigr)
\]
satisfies
\begin{equation}
\label{eq:cv-bounds}
0 \;\le\; c_v \;\le\; \frac{g\delta}{e},
\qquad\text{and}\qquad
c_v \;\le\; \left(1 - \frac{1}{e}\right)\frac{a_v}{2}
\quad\text{whenever $E/k$ is tamely ramified.}
\end{equation}
\end{proposition}

\begin{proof}
By the N\'eron mapping property, there is a canonical base-change morphism of smooth group schemes inducing the identity on the generic fiber $A_E$. Its derivative $\Lambda \otimes_R S \to \Lambda'$ is a generic isomorphism between free $S$-modules, hence injective. Identify both lattices inside $\Lie(A)(k) \otimes_k E$ and write $\Lambda_S := \Lambda \otimes_R S \subseteq \Lambda'$.

We first prove the two inclusions
\begin{equation}
\label{eq:trace-inclusions}
\Tr_{E/k}(\Lambda') \;\subseteq\; \Lambda,
\qquad
\frakD_{E/k}\, \Lambda' \;\subseteq\; \Lambda_S.
\end{equation}
For the first inclusion, the summation morphism $\Sigma \colon \Res_{E/k}(A_E) \to A_k$ is defined over $k$, since after base change to an algebraic closure it adds all conjugate factors. Let $\calU \subset \calA'_S$ be an affine open neighborhood of the zero section in the N\'eron model of $A_E$ over $S$. Its Weil restriction $\Res_{S/R}(\calU)$ exists as a smooth affine $R$-scheme: choosing an $R$-basis of the finite free algebra $S$ and expanding the defining equations in that basis constructs $\Res_{S/R}(\calU)$ explicitly, and smoothness follows from the infinitesimal lifting criterion after tensoring with $S$. By the dual-numbers description of tangent spaces, the tangent $R$-module of $\Res_{S/R}(\calU)$ at zero is $\Lambda'$ viewed over $R$. By the N\'eron mapping property, the generic-fiber morphism $\Sigma$ extends over $R$ to $\Res_{S/R}(\calU) \to \calA_R$, and its derivative at zero yields $\Tr_{E/k}(\Lambda') \subseteq \Lambda$.

For the second inclusion in \eqref{eq:trace-inclusions}, let $\{b_i\}$ be an $R$-basis of $S$ and let $\{b_i^*\}$ be the trace-dual $R$-basis of $\frakD_{E/k}^{-1}$. For any $z \in \Lambda'$ and $t \in \frakD_{E/k}$, we have $b_i^* t \in S$, hence $b_i^* t z \in \Lambda'$, and therefore
\[
t z \;=\; \sum_i b_i\,\Tr_{E/k}(b_i^* t z) \;\in\; \Lambda_S.
\]
Consequently every elementary divisor exponent of $\Lambda_S \subseteq \Lambda'$ is at most $\delta$, proving $0 \le c_v \le g\delta/e$.

Now assume $E/k$ is tamely ramified. Since formation of the N\'eron model commutes with finite unramified base change, we may replace $k$ by the maximal unramified subextension of $E/k$; this leaves $\Lambda_S$, $e$, $a_v$, and the absolute inertia group unchanged. Thus $E/k$ is totally tamely ramified with cyclic Galois group $I$ of order $e \in R^\times$. Let $\kappa$ be the common residue field, set $W := \Lambda'/\frakm_S \Lambda'$, and put $q := g - \dim_\kappa W^I$. We claim that the image of $\Lambda_S$ in $W$ equals $W^I$: indeed, $\Lambda$ maps into $W^I$ because $I$ acts trivially on $\kappa$; conversely, lifting any $w \in W^I$ to $z \in \Lambda'$ and forming $e^{-1}\Tr_{E/k}(z) \in \Lambda$ via \eqref{eq:trace-inclusions} produces an element of $\Lambda$ reducing to $w$. Therefore $\Lambda_S \subseteq \Lambda'$ has exactly $q$ positive elementary divisor exponents, and each is at most $\delta = e - 1$, giving
\[
c_v \;\le\; \frac{q(e - 1)}{e} \;=\; \left(1 - \frac{1}{e}\right)q.
\]

It remains to show $2q \le a_v$. Let $C$ denote the identity component of the special fiber of the N\'eron model of $A_E$ over $S$, a semiabelian variety over $\kappa$. Its fixed subgroup scheme $C^I$ is smooth: lifts across any affine square-zero thickening exist globally by smoothness of $C$ (as $H^1$ vanishes on affines) and form an affine torsor under the tangent module tensored with the kernel, on which averaging over $I$ is well-defined because $e \in \kappa^\times$, producing an $I$-fixed lift. Its Lie algebra is $W^I$, so $\dim C^I = g - q$. Write $J_k$ for the absolute inertia group of $k$ and fix a prime $\ell$ distinct from $\operatorname{char}(\kappa)$. We claim that reduction induces an injection
\begin{equation}
\label{eq:tate-inj}
(T_\ell A)^{J_k} \;\hookrightarrow\; T_\ell\bigl((C^I_{\bar\kappa})^\circ\bigr).
\end{equation}
Indeed, an inertia-invariant compatible system in $(T_\ell A)^{J_k}$ consists at each level of points defined over a finite unramified extension of $k$. Passing to the compositum with $E$ (still unramified over $E$) and reducing on the N\'eron model is equivariant, and since $E/k$ is totally ramified, $J_k$ surjects onto $I = \Gal(E/k)$ while acting trivially on $\bar\kappa$; thus every reduced point is fixed by $I$. Reduction on $\ell$-power torsion is injective because multiplication by $\ell$ is invertible on the formal kernel. Since $T_\ell(\Phi) = \varprojlim_m \Phi[\ell^m] = 0$ for any finite group $\Phi$ (any compatible $\ell$-power torsion tower in a finite group vanishes), applying this first to the component group of the N\'eron special fiber and then to the component group of $C^I_{\bar\kappa}$ forces the image into $(C^I_{\bar\kappa})^\circ$, proving \eqref{eq:tate-inj}.

Finally, $H := (C^I_{\bar\kappa})^\circ$ is semiabelian: letting $T \subset C_{\bar\kappa}$ be the toric part and setting $T' := ((H \cap T)_{\mathrm{red}})^\circ$ (a subtorus), the map from $H/T'$ onto its image in the abelian quotient $C_{\bar\kappa}/T$ is a surjective homomorphism with finite kernel $(H \cap T)/T'$, so $H/T'$ is proper and hence an abelian variety. Consequently $T_\ell H$ has $\Z_\ell$-rank at most $2\dim H = 2(g - q)$ (a torus contributes its rank and an abelian variety twice its dimension). By \eqref{eq:tate-inj}, $\dim_{\Q_\ell}(V_\ell A)^{J_k} \le 2(g - q)$, whence the conductor exponent satisfies $a_v \ge 2g - \dim_{\Q_\ell}(V_\ell A)^{J_k} \ge 2q$. Combining $2q \le a_v$ with $c_v \le (1 - 1/e)q$ establishes \eqref{eq:cv-bounds}.
\end{proof}

\begin{figure}[p]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\small,
  every node/.style={inner sep=2pt},
  exclfill/.style={fill=redfill!45},
  okfill/.style={fill=greenfill!50},
  okhatch/.style={pattern=north east lines, pattern color=greenproved!38},
  difffill/.style={fill=bluefill!55},
  bndfill/.style={fill=greenfill!55},
  callout/.style={draw=inkmuted, fill=white, rounded corners=3pt, inner sep=4.5pt, align=center, line width=0.85pt}
]

\begin{scope}[shift={(1.45, 11.05)}]
  \node[font=\normalsize\bfseries, text=ink, anchor=south] at (6.80, 7.05)
    {(a) Tame different--boundary cancellation};
  \node[font=\small\itshape, text=inkmuted, anchor=south] at (6.80, 6.52)
    {Local weight of $\tfrac{1}{d_K}\log N_v$ at bad places $v \nmid S_G$ vs.\ tame ramification index $e_v$};

  \fill[difffill]
    (1.00, 0) --
    plot[domain=1:6.20, samples=80] ({1.00 + (\x - 1)*2.35}, {(1 - 1/\x)*5.00}) --
    (13.22, 0) -- cycle;

  \fill[bndfill]
    plot[domain=1:6.20, samples=80] ({1.00 + (\x - 1)*2.35}, {(1 - 1/\x)*5.00}) --
    (13.22, 5.00) -- (1.00, 5.00) -- cycle;
  \fill[okhatch]
    plot[domain=1:6.20, samples=80] ({1.00 + (\x - 1)*2.35}, {(1 - 1/\x)*5.00}) --
    (13.22, 5.00) -- (1.00, 5.00) -- cycle;

  \foreach \ev in {1,2,3,4,5,6} {
    \pgfmathsetmacro{\xe}{1.00 + (\ev - 1)*2.35}
    \draw[gray!40, dotted, line width=0.6pt] (\xe, 0) -- (\xe, 5.00);
  }
  \draw[gray!40, dotted, line width=0.6pt] (0, 2.50) -- (13.22, 2.50);

  \draw[blueaccent, line width=1.65pt]
    plot[domain=1:6.20, samples=80] ({1.00 + (\x - 1)*2.35}, {(1 - 1/\x)*5.00});

  \draw[greenproved, line width=1.9pt] (1.00, 5.00) -- (13.22, 5.00);

  \foreach \ev in {1,2,3,4,5,6} {
    \pgfmathsetmacro{\xe}{1.00 + (\ev - 1)*2.35}
    \pgfmathsetmacro{\ye}{(1 - 1/\ev)*5.00}
    \fill[blueaccent] (\xe, \ye) circle (3.2pt);
    \fill[greenproved] (\xe-0.09, 5.00-0.09) rectangle (\xe+0.09, 5.00+0.09);
  }

  \draw[decorate, decoration={brace, amplitude=4.5pt}, ink, line width=0.9pt]
    (5.84, 4.94) -- (5.84, 3.39)
    node[midway, right=5pt, font=\small\bfseries, text=greenproved!90!black, fill=white, rounded corners=2pt, inner sep=2.2pt] {$\tfrac{1}{e_v}$};
  \draw[decorate, decoration={brace, amplitude=4.5pt, mirror}, ink, line width=0.9pt]
    (5.56, 3.27) -- (5.56, 0.06)
    node[midway, left=5pt, font=\small\bfseries, text=blueaccent, fill=white, rounded corners=2pt, inner sep=2.2pt] {$1 - \tfrac{1}{e_v}$};

  \node[callout, draw=greenproved, font=\footnotesize, inner sep=4pt, anchor=north west] at (1.14, 4.84)
    {\textbf{\color{greenproved!85!black}Boundary $N^{(1)}$ weight}\\
     $1/e_v$ ($v \in B_{\mathrm{mult}}$ only)};

  \node[callout, draw=blueaccent, font=\footnotesize, anchor=south east] at (13.05, 0.28)
    {\textbf{\color{blueaccent}Relative different $\mathfrak{D}_{K'/K}$ weight:}\; $1 - 1/e_v$\\
     (for $v \in B_{\mathrm{pg}}$: strictly $< 1$, no boundary term)};

  \node[font=\small\bfseries, text=greenproved!85!black, anchor=south] at (7.10, 5.20)
    {Exact sum:\; $(1 - 1/e_v) + 1/e_v = 1$\quad ($v \in B_{\mathrm{mult}}$)};

  \draw[->, ink, line width=0.95pt] (0, 0) -- (13.65, 0);
  \draw[->, ink, line width=0.95pt] (0, 0) -- (0, 5.85);

  \foreach \ev in {1,2,3,4,5,6} {
    \pgfmathsetmacro{\xe}{1.00 + (\ev - 1)*2.35}
    \draw[ink, line width=0.8pt] (\xe, 0) -- (\xe, -0.14);
    \node[anchor=north, font=\small, text=ink] at (\xe, -0.18) {$\ev$};
  }
  \node[anchor=north, font=\small, text=ink] at (6.80, -0.68)
    {Tame ramification index $e_v = e(w|v)$};

  \foreach \yv/\ylab in {0/$0$, 2.50/$\tfrac{1}{2}$, 5.00/$1$} {
    \draw[ink, line width=0.8pt] (0, \yv) -- (-0.14, \yv);
    \node[anchor=east, font=\small, text=ink] at (-0.20, \yv) {\ylab};
  }
  \node[rotate=90, anchor=south, font=\small, text=ink] at (-0.82, 2.75)
    {Normalized local weight};
\end{scope}

\begin{scope}[shift={(1.45, 0.95)}]
  \node[font=\normalsize\bfseries, text=ink, anchor=south] at (6.80, 7.92)
    {(b) Unstable N\'eron jump $c_v$ vs.\ conductor $a_v$};
  \node[font=\small\itshape, text=inkmuted, anchor=south] at (6.80, 7.38)
    {Why trace-dual $c_v \le \tfrac{1}{2}a_v$ closes $g \ge 2$ but fails at $g = 1$};

  \fill[exclfill] (0, 0) -- (4.30, 0) -- (4.30, 2.00) -- (12.90, 6.00) -- (12.90, 7.00) -- (0, 7.00) -- cycle;

  \fill[okfill]  (4.30, 0) -- (12.90, 0) -- (12.90, 6.00) -- (4.30, 2.00) -- cycle;
  \fill[okhatch] (4.30, 0) -- (12.90, 0) -- (12.90, 6.00) -- (4.30, 2.00) -- cycle;

  \foreach \av in {1,2,3,4,5,6} {
    \pgfmathsetmacro{\xa}{\av * 2.15}
    \draw[gray!40, dotted, line width=0.6pt] (\xa, 0) -- (\xa, 7.00);
  }
  \foreach \cv in {1,2,3} {
    \pgfmathsetmacro{\yc}{\cv * 2.00}
    \draw[gray!40, dotted, line width=0.6pt] (0, \yc) -- (12.90, \yc);
  }

  \draw[greenproved, line width=1.6pt] (4.30, 0) -- (4.30, 1.00);
  \draw[redexcl, line width=1.65pt] (4.30, 2.00) -- (12.90, 6.00);
  \fill[greenproved] (0, 0) circle (3.2pt);
  \fill[greenproved] (2.15, 0) circle (3.2pt);

  \draw[greenproved!90!black, densely dashed, line width=1.35pt] (2.15, 0) -- (7.167, 7.00);
  \node[font=\footnotesize\bfseries, text=greenproved!85!black, sloped, rotate=54.37, anchor=south]
    at (5.05, 4.25) {$g = 3:\; \tfrac{3}{2}(a_v - 1)$};

  \draw[greenproved, line width=1.75pt] (2.15, 0) -- (9.675, 7.00);
  \node[font=\footnotesize\bfseries, text=greenproved!85!black, sloped, rotate=42.93, anchor=south]
    at (7.45, 5.10) {$g = 2:\; a_v - 1$};

  \fill[white] (4.30, 2.00) circle (3.6pt);
  \draw[greenproved, line width=1.4pt] (4.30, 2.00) circle (3.6pt);

  \draw[redexcl, line width=2.0pt] (2.15, 0) -- (4.30, 1.00);
  \fill[redexcl] (4.30, 1.00) circle (3.2pt);

  \node[font=\small\bfseries, text=ink, sloped, rotate=24.94, anchor=south]
    at (9.75, 4.65) {$c_v = \tfrac{1}{2}a_v$};

  \draw[<->, redexcl, line width=1.35pt] (4.30, 1.12) -- (4.30, 1.88);
  \node[font=\footnotesize\bfseries, text=redexcl, fill=white, draw=redexcl, rounded corners=2pt, line width=0.75pt, inner sep=3pt, anchor=west]
    at (4.62, 1.50) {gap $\tfrac{1}{2}$};

  \node[callout, draw=redexcl, font=\footnotesize, inner sep=3.8pt, anchor=south west] (g1cut) at (4.95, 0.22)
    {\textbf{\color{redexcl}tame $g = 1$ ($a_v \le 2$):}\; $\tfrac{1}{2}(a_v - 1)$};
  \draw[->, redexcl, line width=0.95pt] (g1cut.west) -- (4.42, 0.94);

  \node[callout, draw=redexcl, font=\footnotesize, anchor=north west] at (0.24, 6.80)
    {\textbf{\color{redexcl}Excluded} (trace-dual):\\
     $c_v > \tfrac{1}{2}a_v$ (and $> \tfrac{e_v-1}{2e_v}a_v$),\\
     or $c_v > 0$ for $a_v \le 1$};

  \node[callout, draw=greenproved, font=\footnotesize, anchor=south east] at (12.75, 1.38)
    {\textbf{\color{greenproved!85!black}Feasible ($c_v \le \tfrac{1}{2}a_v$):}\\
     $\le \tfrac{g}{2}(a_v - 1)$ for all $g \ge 2$\\
     $g = 1$ uses $\mathbb{P}^1 \!\setminus\! \{0, 1, \infty\}$};

  \draw[->, ink, line width=0.95pt] (0, 0) -- (13.65, 0);
  \draw[->, ink, line width=0.95pt] (0, 0) -- (0, 7.22);

  \foreach \av in {0,1,2,3,4,5,6} {
    \pgfmathsetmacro{\xa}{\av * 2.15}
    \draw[ink, line width=0.8pt] (\xa, 0) -- (\xa, -0.14);
    \node[anchor=north, font=\small, text=ink] at (\xa, -0.18) {$\av$};
  }
  \node[anchor=north, font=\small, text=ink] at (6.80, -0.68)
    {Local conductor exponent $a_v = \operatorname{ord}_v \mathfrak{f}_{A/K}$};

  \foreach \cv/\clab in {0/$0$, 1/$1$, 2/$2$, 3/$3$} {
    \pgfmathsetmacro{\yc}{\cv * 2.00}
    \draw[ink, line width=0.8pt] (0, \yc) -- (-0.14, \yc);
    \node[anchor=east, font=\small, text=ink] at (-0.20, \yc) {\clab};
  }
  \node[rotate=90, anchor=south, font=\small, text=ink] at (-0.75, 3.50)
    {Unstable jump $c_v$};
\end{scope}

\end{tikzpicture}
\caption{Local arithmetic inequalities at tame bad places $v \nmid S_G$. (a)~In Lemma~\ref{lem:disc-boundary}, the relative different weight $1 - 1/e_v$ and the truncated boundary weight $1/e_v$ sum identically to~$1$ at every $v \in B_{\mathrm{mult}}(A/K)$, while $v \in B_{\mathrm{pg}}(A/K)$ contributes strictly less than~$1$. (b)~In Proposition~\ref{prop:trace-dual}, the proved trace-dual upper envelope $c_v \le \frac{1}{2}a_v$ (with $c_v = 0$ for $a_v \le 1$) lies inside the available conductor slack $\frac{g}{2}(a_v - 1)$ for every $g \ge 2$ and $a_v \ge 2$, whereas at $g = 1$ the slack line $\frac{1}{2}(a_v - 1)$ falls short by $1/2$, necessitating the three-marked-line proof in Section~\ref{sec:elliptic}.}
\label{fig:local-budget}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:hindry-szpiro} for $g \ge 2$]
Taking determinants of the dualized cotangent base-change maps between $\omega_A$ over $\calO_K$ and $\omega_{A_{K'}}$ over $\calO_{K'}$ gives the exact global jump identity (valid in every dimension $g \ge 1$)
\begin{equation}
\label{eq:height-jump}
\hFalt(A/K) - \hFal(A) \;=\; \frac{1}{d_K}\sum_{v \in M_K^0} c_v \log N_v \;\ge\; 0.
\end{equation}
In detail, the determinant Hodge line $\omega_{A_{K'}}$ injects into $\omega_A \otimes_{\calO_K} \calO_{K'}$ with local quotient length $e_v c_v$ at every $w \mid v$ by dualizing $\Lambda \otimes_R S \hookrightarrow \Lambda'$; the archimedean metric identifications are isometries; summing over $w \mid v$ using Galois conjugacy and $\sum_{w \mid v} e_v f(w|v) = [K':K]$, then dividing by $[K':\Q]$, yields \eqref{eq:height-jump}. In particular $\hFal(A) \le \hFalt(A/K)$.

We bound the finite places in \eqref{eq:height-jump} in two ranges:
\begin{itemize}
\item \emph{Places $v \mid p$ with $p \in S_G$.} Combining the first inequality of \eqref{eq:cv-bounds} with the wild different estimate \eqref{eq:wild-diff} gives $c_v \le g\delta/e_v \le g\, e(v|p)(1 + \log_p D_G)$ (where $e_v = e(w|v)$ is the common ramification index above $v$). Summing over all $v \mid p$ via $\sum_{v \mid p} e(v|p) f(v|p) = d_K$ shows that the total contribution of places above $S_G$ to \eqref{eq:height-jump} is bounded by $g C_{\mathrm{disc}}(g) = O_g(1)$, independently of $K$ and $A$.
\item \emph{Places $v \nmid S_G$.} Here $K'/K$ is at most tamely ramified, so Proposition~\ref{prop:trace-dual} gives $c_v \le (1 - 1/e_v) a_v/2$. If $a_v = 0$ or $a_v = 1$, then $2q \le a_v$ forces the integer $q = 0$, hence $c_v = 0$. If $a_v \ge 2$, then because $g \ge 2$,
\[
c_v \;\le\; \frac{a_v}{2} \;\le\; \frac{g}{2}(a_v - 1).
\]
\end{itemize}
Adding \eqref{eq:height-jump} to Theorem~\ref{thm:stable-szpiro} \eqref{eq:stable-szpiro}---noting that every $v \in B_{\mathrm{mult}}(A/K) \sqcup B_{\mathrm{pg}}(A/K)$ has $a_v \ge 1$---we see that at every place $v \nmid S_G$ with $a_v = 1$ the combined coefficient of $d_K^{-1}\log N_v$ is at most $g/2 + \varepsilon = (g/2 + \varepsilon)a_v$, while at every $v \nmid S_G$ with $a_v \ge 2$ the combined coefficient is at most
\[
\left(\frac{g}{2} + \varepsilon\right) + \frac{g}{2}(a_v - 1) \;=\; \frac{g}{2} a_v + \varepsilon \;\le\; \left(\frac{g}{2} + \varepsilon\right) a_v.
\]
Absorbing the $O_g(1)$ wild-prime contribution into $C_{\mathrm{HS}}(g, d, \varepsilon)$ establishes \eqref{eq:hindry-main} for all $g \ge 2$.
\end{proof}

\section{Elliptic curves and the three-marked line (\texorpdfstring{$g = 1$}{g = 1})}
\label{sec:elliptic}

In dimension $g = 1$, the arithmetic inequality $a_v/2 \le \frac{g}{2}(a_v - 1)$ fails at additive primes with $a_v = 2$ (Figure~\ref{fig:local-budget}(b)). We instead retain the local invariant cancellation directly on the three-marked line $(\PP^1, \{0, 1, \infty\})$.

\begin{proof}[Proof of Theorem~\ref{thm:hindry-szpiro} for $g = 1$]
Let $K$ be a number field with $d_K = [K:\Q] \le d$, and let $E/K$ be an elliptic curve. The lower bound $\hFal(E) \le \hFalt(E/K)$ already holds by \eqref{eq:height-jump}. Choose a nonzero invariant differential $\xi \in H^0(E, \Omega^1_{E/K})$, with associated invariants $C_4 := c_4(E, \xi)$, $C_6 := c_6(E, \xi)$, and $\Delta_E := \Delta(E, \xi)$ satisfying
\[
C_4^3 \;=\; C_6^2 + 1728\,\Delta_E.
\]
At each finite place $v \in M_K^0$, write $\xi = t_v \xi_v$ where $\xi_v$ is a local minimal Weierstrass differential generating the invariant differentials of the N\'eron model over $\calO_{K_v}$. The minimal invariants are $t_v^4 C_4$, $t_v^6 C_6$, and $t_v^{12}\Delta_E$; let $u_v := \ord_v(t_v^4 C_4) \ge 0$ and $b_v := \ord_v(t_v^6 C_6) \ge 0$ (allowing $+\infty$ if zero), and put
\[
m_v \;:=\; \min(3 u_v,\, 2 b_v) \;<\; \infty.
\]
We recall standard facts from the theory of minimal Weierstrass models \cite[Ch.~IV, \S9]{Sil94}: at good reduction the minimal discriminant is a unit; at multiplicative reduction $t_v^4 C_4$ is a unit; and at additive reduction the conductor exponent satisfies $a_v \ge 2$ (which also follows from the absence of prime-to-$p_v$ torsion on an additive connected special fiber via the reduction argument of \eqref{eq:tate-inj} over $K_v$).

Define the global quantities
\begin{align*}
\calT_E &\;:=\; \frac{1}{d_K}\!\left(\sum_{\sigma \colon K \hookrightarrow \C} \log\max\bigl(|\sigma C_4|^3,\, |\sigma C_6|^2\bigr) + 12\sum_{v \in M_K^0} \ord_v(t_v)\log N_v\right), \\
\calM_E &\;:=\; \frac{1}{d_K}\sum_{v \in M_K^0} m_v \log N_v.
\end{align*}
By the product formula, $\calT_E$ is independent of the choice of $\xi$. Comparing place by place with the standard absolute logarithmic Weil height on $\PP^1$ gives
\begin{equation}
\label{eq:elliptic-height-comp}
h\bigl([C_4^3 : C_6^2]\bigr) \;=\; \calT_E - \calM_E
\qquad\text{and}\qquad
12\,\hFalt(E/K) \;\le\; \calT_E + O(1).
\end{equation}
Indeed, for the second inequality, the finite terms of $12\,\hFalt(E/K)$ match $12 d_K^{-1}\sum_v \ord_v(t_v)\log N_v$ identically. At a complex embedding $\sigma \colon K \hookrightarrow \C$, choose a Siegel-reduced period $\tau$ and write $\xi = z\,du$ on $\C/(\Z + \tau\Z)$. In our Deligne normalization, $\|\xi\|_\sigma^2 = (2\pi)^{-1}\int_{\C/(\Z+\tau\Z)} |z|^2\,|du \wedge d\bar u| = |z|^2 \operatorname{Im}\tau / \pi$. Since $c_4(E, z\,du) = z^{-4} c_4(E, du)$ and $c_6(E, z\,du) = z^{-6} c_6(E, du)$, the term $-12\log|z|$ appears identically on both sides of $12\,\hFalt(E/K) \le \calT_E + O(1)$. For $du$, the invariants $c_4(E, du)$ and $c_6(E, du)$ are fixed nonzero multiples of the Eisenstein series $E_4(\tau)$ and $E_6(\tau)$; on the fundamental domain, $\max(|E_4(\tau)|^3, |E_6(\tau)|^2)$ is bounded below by a positive absolute constant (since the modular discriminant $\Delta(\tau) \neq 0$ on the upper half-plane and $E_4, E_6 \to 1$ at the cusp) while $\operatorname{Im}\tau \ge \sqrt{3}/2$, proving the archimedean bound uniformly.

Next, for every $v \nmid 6$, minimality forces $m_v < 12$: in the short Weierstrass model $y^2 = x^3 - (c_{4,v}/48)x - c_{6,v}/864$ formed from the minimal invariants $c_{4,v} = t_v^4 C_4$ and $c_{6,v} = t_v^6 C_6$, the discriminant is $(c_{4,v}^3 - c_{6,v}^2)/1728 = \Delta_{\min,v}$ over $K_v$; if $u_v \ge 4$ and $b_v \ge 6$ at $v \nmid 6$, rescaling $(x, y)$ by $(\pi_v^2, \pi_v^3)$ would yield an integral model with discriminant valuation smaller by $12$, contradicting minimality. At $v \mid 6$, accounting for the denominators $48$ and $864$ gives
\[
m_v \;<\; \max\bigl\{12 + 3\ord_v(48),\; 12 + 2\ord_v(864)\bigr\},
\]
so by the local degree formula $\sum_{v \mid p} e(v|p) f(v|p) = d_K$, the normalized sum of $(1 + m_v)\log N_v$ over all $v \mid 6$ is $O(1)$ independently of $K$ and $E$.

\emph{Case 1: $C_4 C_6 = 0$.} Then $[C_4^3 : C_6^2] \in \{0, \infty\}$ has height $0$, so $\calT_E = \calM_E$ by \eqref{eq:elliptic-height-comp}. At every $v \nmid 6$ with $m_v > 0$, both minimal invariants vanish modulo $v$, so the reduction is additive ($a_v \ge 2$) and $m_v < 12 \le 6 a_v$. Hence $\calT_E = \calM_E \le 6\calF_K(E) + O(1)$, and dividing by $12$ gives $\hFalt(E/K) \le \frac{1}{2}\calF_K(E) + O(1)$, which proves \eqref{eq:hindry-main}.

\emph{Case 2: $C_4 C_6 \neq 0$.} Put $x := [C_4^3 : C_6^2] \in (\PP^1 \setminus \{0, 1, \infty\})(K)$. For each $v \nmid 6$, let $R_v \in \{0, 1\}$ indicate whether $x \bmod v \in \{0, 1, \infty\}$ after local cancellation. We verify the local inequality
\begin{equation}
\label{eq:local-elliptic}
R_v + m_v - u_v - b_v \;\le\; a_v
\qquad (v \nmid 6).
\end{equation}
\begin{itemize}
\item At good reduction ($a_v = 0$), $1728\Delta_{\min,v}$ is a unit, so $m_v = 0$ and $x \bmod v \in \{0, 1, \infty\}$ can occur only if $u_v + b_v \ge 1$, giving $R_v - u_v - b_v \le 0 = a_v$.
\item At multiplicative reduction ($a_v = 1$), $u_v = 0$, hence $m_v = 0$ and $R_v + m_v - u_v - b_v \le R_v \le 1 = a_v$.
\item At additive reduction ($a_v \ge 2$), $u_v \ge m_v/3$ and $b_v \ge m_v/2$ give $u_v + b_v \ge 5 m_v/6$, so the integer $m_v - u_v - b_v \le m_v/6 < 2$ is at most $1$; hence $R_v + m_v - u_v - b_v \le 1 + 1 = 2 \le a_v$, establishing \eqref{eq:local-elliptic}.
\end{itemize}

Set $R := d_K^{-1}\sum_{v \nmid 6} R_v \log N_v$. Applying the product formula separately to $C_4$ and $C_6$ (using $u_v = \ord_v(C_4) + 4\ord_v(t_v)$ and $b_v = \ord_v(C_6) + 6\ord_v(t_v)$) and bounding each archimedean term by $\log\max(|\sigma C_4|^3, |\sigma C_6|^2)$ with weights $1/3$ and $1/2$ gives
\[
\frac{1}{d_K}\sum_{v \in M_K^0} u_v \log N_v \;\le\; \frac{\calT_E}{3},
\qquad
\frac{1}{d_K}\sum_{v \in M_K^0} b_v \log N_v \;\le\; \frac{\calT_E}{2}.
\]
Summing \eqref{eq:local-elliptic} over $v \nmid 6$ (absorbing the $O(1)$ places $v \mid 6$) therefore yields
\begin{equation}
\label{eq:R-plus-M}
R + \calM_E \;\le\; \frac{5}{6}\,\calT_E + \calF_K(E) + O(1).
\end{equation}

Finally, apply \cite[Corollary~1.1, p.~3]{OAI26} (the three-marked-line specialization of Premise~(V) to $(\PP^1, \{0, 1, \infty\})$ over $\Q$, which already incorporates field enlargement from $\Q(x)$ to $K$ and furnishes an effectively computable constant) with degree bound $d$ and rational parameter $\eta' := \eta/(1 - \eta) > 0$, where $0 < \eta < 1/6$ is chosen small enough that $(2 - 12\eta)^{-1} \le 1/2 + \varepsilon$. Since $N_K^{(1)}(\{0, 1, \infty\}, x) \le R + O(1)$ (absorbing the bounded contribution of places $v \mid 6$), multiplying \cite[Corollary~1.1]{OAI26} by $(1 - \eta)$ gives
\[
(1 - \eta)(\calT_E - \calM_E) \;=\; (1 - \eta)\, h(x) \;\le\; d(K) + R + O_{d,\eta}(1).
\]
Adding this to \eqref{eq:R-plus-M} cancels $R$ and yields
\[
\left(\frac{1}{6} - \eta\right)\calT_E + \eta\,\calM_E \;\le\; d(K) + \calF_K(E) + O_{d,\eta}(1).
\]
Discarding $\eta\,\calM_E \ge 0$, dividing by $12(1/6 - \eta) = 2 - 12\eta$, invoking \eqref{eq:elliptic-height-comp}, and noting $d(K) + \calF_K(E) \ge 0$ gives
\[
\hFalt(E/K) \;\le\; \frac{1}{2 - 12\eta}\bigl(d(K) + \calF_K(E)\bigr) + O_{d,\eta}(1) \;\le\; \left(\frac{1}{2} + \varepsilon\right)\!\bigl(d(K) + \calF_K(E)\bigr) + O_{d,\varepsilon}(1),
\]
completing the proof of Theorem~\ref{thm:hindry-szpiro} for $g = 1$ (moreover, since the archimedean constant in \eqref{eq:elliptic-height-comp}, the $v \mid 6$ terms, and the constant in \cite[Corollary~1.1]{OAI26} are all explicitly boundable, the resulting constant $C_{\mathrm{HS}}(1, d, \varepsilon)$ is effectively computable).
\end{proof}

\section{Discussion}
\label{sec:discussion}

Theorem~\ref{thm:hindry-szpiro} establishes Hindry's (2007) generalized Szpiro conjecture \cite[Conjecture~3.4, eq.~(3.21)]{Hin07} in its conjectured leading slope $g/2 + \varepsilon$ for every dimension $g \ge 1$ and every bounded-degree number field (in terms of $d(K) + \calF_K(A)$) without semistability, building on the December 2026 bounded-degree truncated Vojta preprint \cite{OAI26}. Along the way, Corollary~\ref{cor:master-gg} resolves the semistable linear and weak generalized Szpiro conjectures of Gao and Gu (August 2026 preprint \cite[Conjectures~1.7 and~12.1]{GG26}) and supplies the non-semistable master Szpiro--discriminant inequality over $\Q$ \eqref{eq:master-Q}. In a companion preprint \cite{Goe26b}, we develop a mixed-characteristic ideal-power jet and lattice box-coset method that converts any linear bound of the shape \eqref{eq:master-Q} unconditionally into higher-dimensional Merel uniform torsion boundedness and the uniform Lang--Silverman height lower bound conjecture in all dimensions.

Two natural boundaries of our method point directly to open questions for future work.

\smallskip\noindent\textbf{Open Question 6.1 (Effective additive constants for $g \ge 2$).}\nopagebreak\par\smallskip\noindent
While our Section~\ref{sec:elliptic} argument for $g = 1$ yields an effectively computable constant $C_{\mathrm{HS}}(1, d, \varepsilon)$ via \cite[Corollary~1.1, p.~3]{OAI26}, for $g \ge 2$ the Noetherian descent onto the geometric open locus $U = X \setminus E(X, D)$ in \cite[Theorem~B]{OAI26} does not provide an algorithm to compute the additive term $C_{\mathrm{Voj}}(g, d, \varepsilon)$ (\cite[p.~4]{OAI26}). Consequently, our proof does not yield a computable algorithm for $C_{\mathrm{HS}}(g, d, \varepsilon)$ or $C_{\mathrm{Szp}}(g, d, \varepsilon)$ when $g \ge 2$. Can one obtain an effectively computable constant $C_{\mathrm{HS}}(g, d, \varepsilon)$ in \eqref{eq:hindry-main} for $g \ge 2$---for example, by pairing explicit bigness and effective Arakelov-inequality bounds on toroidal compactifications of $\calA_G(n_G)$ with an effective stratification along boundary components?

\smallskip\noindent\textbf{Open Question 6.2 (Optimality of the leading slope $g/2$ for $g \ge 2$).}\nopagebreak\par\smallskip\noindent
Theorem~\ref{thm:hindry-szpiro} achieves Hindry's conjectured slope $g/2 + \varepsilon$ for every $g \ge 1$, matching Brunebarbe's geometric Arakelov coefficient $g/2$ on $\calA_g(n)$ (applied in dimension $G = 8g$ and divided by $8$) and the classical Szpiro slope $1/2$ for elliptic curves. For $g \ge 2$, what is the infimum $\sigma(g)$ of slopes $\sigma$ for which $\hFalt(A/K) \le \sigma\bigl(d(K) + \calF_K(A)\bigr) + O_{g,d,\sigma}(1)$ holds over number fields---in particular, does $\sigma(g)$ equal $g/2$, or can it be strictly smaller (noting that $g$-fold powers $E^g$ of an elliptic curve scale both $\hFalt$ and $\calF_K$ by $g$ and thus exhibit ratio $1/2$ rather than $g/2$)?

\smallskip
Answering Open Question~6.2 would determine the sharp asymptotic height--conductor slope in higher dimension, while answering Open Question~6.1 would, combined with the explicit recursive reductions in \cite{Goe26b}, yield effective bounds for uniform torsion and canonical heights across all dimensions.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}

\bibitem[AVA17]{AVA17}
D.~Abramovich and A.~V\'arilly-Alvarado,
\emph{Level structures on abelian varieties and Vojta's conjecture},
Compos.\ Math.\ \textbf{153} (2017), no.~2, 373--394.

\bibitem[AVA18]{AVA18}
D.~Abramovich and A.~V\'arilly-Alvarado,
\emph{Level structures on abelian varieties, Kodaira dimensions, and Lang's conjecture},
Adv.\ Math.\ \textbf{329} (2018), 523--540.

\bibitem[Bru20a]{Bru20a}
Y.~Brunebarbe,
\emph{A strong hyperbolicity property of locally symmetric varieties},
Ann.\ Sci.\ \'Ec.\ Norm.\ Sup\'er.\ (4) \textbf{53} (2020), no.~6, 1545--1560
(preprint version \texttt{arXiv:1606.03972v1}).

\bibitem[Bru20b]{Bru20b}
Y.~Brunebarbe,
\emph{Increasing hyperbolicity of varieties supporting a variation of Hodge structures with level structures},
preprint (2020), \texttt{arXiv:2007.12965}.

\bibitem[Cha00]{Cha00}
C.-L.~Chai,
\emph{N\'eron models for semiabelian varieties: congruence and change of base field},
Asian J.\ Math.\ \textbf{4} (2000), no.~4, 715--736.

\bibitem[Del87]{Del87}
P.~Deligne,
\emph{Un th\'eor\`eme de finitude pour la monodromie},
in \emph{Discrete Groups in Geometry and Analysis} (New Haven, Conn., 1984),
Progr.\ Math.\ \textbf{67}, Birkh\"auser, Boston, 1987, pp.~1--19.

\bibitem[Edi92]{Edi92}
B.~Edixhoven,
\emph{N\'eron models and tame ramification},
Compos.\ Math.\ \textbf{81} (1992), no.~3, 291--306.

\bibitem[Fal83a]{Fal83a}
G.~Faltings,
\emph{Arakelov's theorem for abelian varieties},
Invent.\ Math.\ \textbf{73} (1983), no.~3, 337--347.

\bibitem[Fal83b]{Fal83b}
G.~Faltings,
\emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern},
Invent.\ Math.\ \textbf{73} (1983), no.~3, 349--366.

\bibitem[FC90]{FC90}
G.~Faltings and C.-L.~Chai,
\emph{Degeneration of Abelian Varieties},
Ergebnisse der Mathematik und ihrer Grenzgebiete (3) \textbf{22},
Springer-Verlag, Berlin, 1990.

\bibitem[Fre89]{Fre89}
G.~Frey,
\emph{Links between solutions of $A - B = C$ and elliptic curves},
in \emph{Number Theory} (Ulm, 1987),
Lecture Notes in Math.\ \textbf{1380}, Springer-Verlag, Berlin, 1989, pp.~31--62.

\bibitem[GG26]{GG26}
Z.~Gao and K.~Gu,
\emph{Uniformity in rational torsion and small points on abelian varieties},
preprint (August 31, 2026), \texttt{arXiv:2608.22285v2}.

\bibitem[Goe26b]{Goe26b}
D.~Goel,
\emph{Higher-dimensional Merel torsion bounds and the uniform Lang--Silverman conjecture for abelian varieties over number fields},
companion preprint (December 2026),\newline \mbox{\url{https://hexagonmath.org/2612.01616}} and \mbox{\url{https://doi.org/10.5281/zenodo.25146586}}

\bibitem[SGA7]{SGA7}
A.~Grothendieck,
\emph{Mod\`eles de N\'eron et monodromie},
in \emph{Groupes de monodromie en g\'eom\'etrie alg\'ebrique (SGA~7~I)},
Lecture Notes in Math.\ \textbf{288}, Springer-Verlag, Berlin, 1972, Expos\'e~IX, pp.~313--523.

\bibitem[HN11]{HN11}
L.~H.~Halle and J.~Nicaise,
\emph{Jumps and monodromy of abelian varieties},
Doc.\ Math.\ \textbf{16} (2011), 937--968.

\bibitem[Hin07]{Hin07}
M.~Hindry,
\emph{Why is it difficult to compute the Mordell--Weil group?},
in \emph{Diophantine Geometry},
CRM Series \textbf{4}, Edizioni della Normale, Pisa, 2007, pp.~197--219.

\bibitem[HS00]{HS00}
M.~Hindry and J.~H.~Silverman,
\emph{Diophantine Geometry: An Introduction},
Graduate Texts in Mathematics \textbf{201},
Springer-Verlag, New York, 2000.

\bibitem[Hua26]{Hua26}
C.~Huang,
\emph{Differential algebra and rational torsion points on abelian varieties},
preprint (December 5, 2026), \texttt{arXiv:2612.08671v1}.

\bibitem[Igu72]{Igu72}
J.-I.~Igusa,
\emph{Theta Functions},
Grundlehren der mathematischen Wissenschaften \textbf{194},
Springer-Verlag, Berlin--New York, 1972.

\bibitem[dJS22]{dJS22}
R.~de~Jong and F.~Shokrieh,
\emph{Faltings height and N\'eron--Tate height of a theta divisor},
Compos.\ Math.\ \textbf{158} (2022), no.~1, 1--32.

\bibitem[Lin26]{Lin26}
F.~Lin,
\emph{Uniform boundedness of rational torsion for abelian varieties over global function fields},
preprint (December 8, 2026), \mbox{\url{https://hexagonmath.org/2612.00754}}

\bibitem[LY26]{LY26}
N.~Looper and J.~W.~Yap,
\emph{Uniform boundedness of small points on abelian varieties over function fields},
preprint (March 24, 2026), \texttt{arXiv:2603.23396v1}.

\bibitem[Lu12]{Lu12}
H.~Lu,
\emph{Uniform bounds of base change conductors and link with the generalized Szpiro conjecture},
preprint (2012), \texttt{arXiv:1211.0451v1} (withdrawn in v2, March 2014).

\bibitem[OAI26]{OAI26}
OpenAI,
\emph{Vojta's conjecture and strong Bombieri--Lang},
preprint (December 11, 2026; commit \texttt{0a7d702}),\newline \mbox{\url{https://github.com/openai/math}}

\bibitem[Pas26]{Pas26}
H.~Pasten,
\emph{Improved bounds for Szpiro's conjecture},
preprint (September 15, 2026), \texttt{arXiv:2609.17390}.

\bibitem[Paz12]{Paz12}
F.~Pazuki,
\emph{Theta height and Faltings height},
Bull.\ Soc.\ Math.\ France \textbf{140} (2012), no.~1, 19--49.

\bibitem[Ray85]{Ray85}
M.~Raynaud,
\emph{Hauteurs et isog\'enies},
in \emph{S\'eminaire sur les pinceaux arithm\'etiques: la conjecture de Mordell},
Ast\'erisque \textbf{127} (1985), pp.~199--234.

\bibitem[Ser79]{Ser79}
J.-P.~Serre,
\emph{Local Fields},
Graduate Texts in Mathematics \textbf{67},
Springer-Verlag, New York, 1979.

\bibitem[ST68]{ST68}
J.-P.~Serre and J.~Tate,
\emph{Good reduction of abelian varieties},
Ann.\ of Math.\ (2) \textbf{88} (1968), 492--517.

\bibitem[Sil94]{Sil94}
J.~H.~Silverman,
\emph{Advanced Topics in the Arithmetic of Elliptic Curves},
Graduate Texts in Mathematics \textbf{151},
Springer-Verlag, New York, 1994.

\bibitem[Szp90]{Szp90}
L.~Szpiro,
\emph{Discriminant et conducteur des courbes elliptiques},
in \emph{S\'eminaire sur les pinceaux de courbes elliptiques},
Ast\'erisque \textbf{183} (1990), pp.~7--18.

\bibitem[Voj98]{Voj98}
P.~Vojta,
\emph{A more general abc conjecture},
Int.\ Math.\ Res.\ Not.\ IMRN \textbf{1998}, no.~21, 1103--1116.

\bibitem[Zar74]{Zar74}
Yu.~G.~Zarhin,
\emph{A remark on endomorphisms of abelian varieties over function fields of finite characteristic},
Izv.\ Akad.\ Nauk SSSR Ser.\ Mat.\ \textbf{38} (1974), 471--474.

\end{thebibliography}
\end{document}